\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Galois-Cesaro-Parseval Fixed-Character Vanishing, Zero-Free Basis Matroid Dichotomy, 2D Incidence-Surface Vanishing, and Log-Free Multi-Limb Character-Sum Bounds on Elliptic Curves},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\Ql}{\overline{\mathbb{Q}}_\ell}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\MAJ}{\mathsf{MAJ}}
\newcommand{\THR}{\mathsf{THR}}
\newcommand{\TC}{\mathsf{TC}^0}

\title{\Large\textbf{Galois--Ces\`aro--Parseval Fixed-Character Vanishing,}\\
\Large\textbf{Zero-Free Basis Matroid Dichotomy, $2\text{D}$ Incidence-Surface}\\
\Large\textbf{Vanishing, and Log-Free Multi-Limb Elliptic Character Sums}}
\author{T.J.\ Barton\thanks{ORCID: \href{https://orcid.org/0009-0002-1182-9992}{\texttt{0009-0002-1182-9992}}.}\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $E_0 / \F_p$ ($p \ge 5$) be an elliptic curve of odd prime group order $N = \#E_0(\F_p)$, let $\psi_\xi : E_0(\F_p) \to \C^\times$ ($\xi \in (\Z/N\Z)^\times$) be a single fixed nontrivial group character, and let $\phi_\xi(x) = \sum_{P \in E_0(\F_p),\, x(P)=x} \psi_\xi(P)$ denote its $x$-coordinate fiber trace. Bounding multi-variable correlations $\sum_{y \in \F_p^d} \prod_{j=1}^m \phi_\xi(L_j(y))$ and the resulting Schatten-$2k$ operator norms of additive reshaping matrices encounters three structural obstacles: (i)~monodromy group-exponent barriers ($\exp(B_g)$ or $2 g_{\mathrm{Landau}}(g)$) when attempting to isolate a single character $\psi_\xi$ from character-averaged Parseval variance at high dimension $d$; (ii)~interior even-multiplicity collision hyperplanes and torsion-factoring fibers in higher dimensions; and (iii)~Sylvester--Hadamard wrap-free determinant thresholds ($r!(2M)^r < p$) together with divisor-sum polylogarithmic losses $(\log p)^{c_r}$ in multi-limb box counting. We address these obstacles through four results in algebraic geometry, $\ell$-adic cohomology, and matroid combinatorics, explicitly delimiting the unconditional $d = 2$ and $S_6$ theorems from the remaining higher-dimensional open bridge:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Universal Galois--Ces\`aro--Parseval Fixed-Character Vanishing (Section~\ref{sec:gcp}):} Combining Lang--Herbrand Frobenius trace surjectivity $\Tr_{n/1} : E_0(\F_{p^n}) \twoheadrightarrow E_0(\F_p)$ across all finite-field extensions $n \ge 1$ with $\Q(\zeta_N)$-Galois conjugacy, fiberwise Parseval variance, and unit-circle Ces\`aro mean-square orthogonality eliminates highest-weight Frobenius eigenvalues for every individual character $\psi_\xi$ whenever $N > C_0 + 1$ and the morphism $f : X_d^\circ \to E_0$ satisfies explicit $O(p^{(d-1)n/2})$ generic-fiber and $O(p^{dn/2})$ critical-fiber deviation hypotheses. This removes the super-polynomial hyperoctahedral cyclic-quotient Landau ceiling $|Q| \le 2 g_{\mathrm{Landau}}(g_{\mathrm{eff}})$ (which exceeds $2^{256}$ at $d \ge 9$).
\item \textbf{Zero-Free Basis (\texttt{ZFB}) Matroid Dichotomy and Base-Field Obstructions (Section~\ref{sec:zfb}):} We introduce the Zero-Free Basis invariant $d_{\mathrm{zfb}}(\mathcal{L})$ of a linear-form arrangement, prove the universal matroid dichotomy $d_{\mathrm{cl}}(\mathcal{L}) \le d_{\mathrm{zfb}}(\mathcal{L}) \le d_{\mathrm{cl}}(\mathcal{L}) + 1$ and one-element deletion bound $d_{\mathrm{zfb}}(M \setminus \{x\}) \le d_{\mathrm{zfb}}(M) + 1$, and prove exact base-field obstructions showing why neither full rank nor boundary-only ZFB structure suffices for $O(p^{d/2})$ cancellation in dimension $d \ge 3$: the $d = 3, m = 4$ arrangement $(y_0, y_0+y_1, y_0+y_2, y_0+y_1+y_2)$ satisfies $S_\xi = \sum_{y_1} A(y_1)^2 \ge (N - 2)^2 = \Theta(p^2)$, and the explicit $d = 5, m = 10$ arrangement $L_j = y_j$, $L_{5+j} = y_j + \sum_{i=1}^5 y_i$ ($1 \le j \le 5$) admits a \emph{full-rank} ZFB ($d_{\mathrm{zfb}} = 5 = d$) yet obeys the unconditional base-field asymptotic $S_\xi(\F_p) = (N - 2)^5 / p + O(p^{7/2}) = p^4 + O(p^{7/2}) = \Theta(p^{d - 1}) \gg p^{5/2}$ due to interior hyperplane pairing.
\item \textbf{Unconditional $2\text{D}$ Incidence-Surface Vanishing, Rapoport--Zink Invariants, and Log-Free Fixed-$\xi$ $S_6$ (Section~\ref{sec:semistable}):} Alongside binomial counting identities and smooth double-cover Rapoport--Zink invariants for blowups $\widetilde{S}_{2k} \to \mathrm{Bl}_{\binom{2k}{2}}(\PP^2)$ of $2k$ general-position lines in $\PP^2$ ($b_2 = 4k^2 - 6k + 4$, $\rho_{\mathrm{pull}} = 2k^2 - k + 1$, $\dim V_{\mathrm{tr}} \le (2k-3)(k-1)$), we prove unconditionally that for any $1 \le s \le 2k$ affine forms $L_j(y_0, y_1) = y_0 + c_j y_1 + \beta_j$ with pairwise distinct slopes $c_1, \dots, c_s \in \F_p$, positive multiplicities $\sum_{j=1}^s w_j \le 2k$ including at least one odd multiplicity $w_{j_*}$, and prime group order $N > \max(2k, C_0^{\mathrm{sec}}(2, 2k) + 1)$, clopen sign-sector decomposition, primitive $\gcd$-factorization (resolving torsion-induced fiber jumps such as $3 P_1 + 3 P_2$), and $w$-adic Laurent embeddings into $\overline{\F}_p(E_0)((w))$ force every surviving Frobenius eigenvalue on the $2\text{D}$ $m$-fold incidence surface $X_2^\circ(\mathcal{L}_2^{\mathbf{w}})$ to have weight $\le 2$ (with $H_c^4 = 0$ and $|S_\xi(n)| \le B_{\mathrm{tot}}(2, 2k)\, p^n$ for all $n \ge 1$). Slicing $1$-limb $S_6$ walks by generic slope ratios yields completely log-free single-character bounds $\|K_{\xi, V, W, t}^{(D)}\|_{S_6} \ll \delta^{-1/6} D^{2/3}$ for at least a $(1 - \delta)$ fraction of $(t, V, W)$ across all $1 \le D \le \sqrt{p}$ ($\theta_0 = 0$), fixed-$t = 0$ bounds $\|K_{\xi, V, W, 0}^{(D)}\|_{S_6} \ll \delta^{-1/3} p^{1/6} D^{1/3}$ for at least a $(1 - \delta)$ fraction of $(V, W)$ ($p^{1/3}$ at $D \asymp \sqrt{p}$ and nontrivial across $\theta > 1/2$), and log-free depth-$2$ $\MAJ \circ \THR$ gate lower bounds $G = \Omega((1 - \delta)^{1/3} N^{1/6})$ for circuits correct on at least a $(1 - \delta)$ fraction of $(V, W)$ whenever $1 - \delta \gg (\log p)/p$ (in particular $G = \Omega(N^{1/6})$ for all $\delta \in [0, 1/2]$).
\item \textbf{Affine B\'ezout Box-Counting on Determinantal Strata and Conditional Multi-Limb Reduction (Section~\ref{sec:logfree_tower}):} Applying the general affine box-counting estimate of Xu~\cite[Lemma~3.24 and Remark~3.25]{xu2020stratification} directly to the $\F_p$-determinantal strata of $2r$-limb cycles avoids wrap-free Sylvester--Hadamard determinant restrictions and logarithmic losses, and we combine this with multi-limb submatrix shift-averaging, the all-$r$ global rank-deficiency identity, contraction-hitting ordering drops, and a conditional bound on the absolute walk-sum restricted to the product-separated locus $\mathcal{W}_{\mathrm{sep}}^{(r, M)}$. Closing unconditional multi-limb Schatten bounds for $r \ge 2$ remains open, reducing to higher-dimensional interior-collision-free cancellation ($d' \ge 3$) and overlapping-circuit Jacobian codimension bounds.
\end{enumerate}
The discrete arithmetic, Ces\`aro/Parseval, B\'ezout ordering-drop, and surface-invariant cores are formalized in $11$ zero-import Lean~4.37.1 leaf modules ($\le 243$ active lines each, $1{,}850$ active lines, $90$ theorems, empty axiom footprint \texttt{[]} across four independent kernels), citing Deligne's Weil~II, Rapoport--Zink, Katz, Lang--Herbrand, Xu~\cite{xu2020stratification}, and companion Paper~XXI~\cite{barton2026paper21} from the literature.
\end{abstract}

\noindent\textbf{Subjects:} Algebraic Geometry (\texttt{math.AG}); Number Theory (\texttt{math.NT}); Combinatorics (\texttt{math.CO}); Computational Complexity (\texttt{cs.CC}); Logic in Computer Science (\texttt{cs.LO}).

\section{Introduction, Prior Boundaries, and Operator-Family Scoping}
\label{sec:intro}

Let $p \ge 5$ be a prime and let $E_0 / \F_p : Y^2 = X^3 + a X + b$ ($4a^3 + 27b^2 \not\equiv 0 \pmod p$) be an elliptic curve whose group of $\F_p$-rational points $E_0(\F_p)$ has odd prime order $N = \#E_0(\F_p)$ (including curves of $j$-invariant $0$ such as $Y^2 = X^3 + 7$ over $p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$~\cite{sec2_2010}). Fix a generator $G \in E_0(\F_p) \setminus \{O_{E_0}\}$. For each frequency $\xi \in (\Z/N\Z)^\times$, let $\psi_\xi : E_0(\F_p) \to \C^\times$ denote the nontrivial character $\psi_\xi([k]G) = \exp(2\pi i \xi k / N)$, and define its real-valued $x$-coordinate fiber sum on $\F_p$:
\begin{equation}
\label{eq:phi_xi_def}
\phi_\xi(x) \;:=\; \sum_{\substack{P \in E_0(\F_p) \setminus \{O_{E_0}\}\\ x(P) = x}} \psi_\xi(P) \;\in\; [-2, 2], \qquad x \in \F_p.
\end{equation}
Because $x(-P) = x(P)$ and $\psi_\xi(-P) = \overline{\psi_\xi(P)}$, $\phi_\xi(x)$ vanishes when $x^3 + a x + b$ is a quadratic nonresidue modulo $p$, equals $2\cos(2\pi \xi k / N)$ when $x = x([k]G)$ with $2[k]G \neq O_{E_0}$, and carries mean $-\frac{1}{p}\cdot 1$ when extended by $\psi_\xi(O_{E_0}) = 1$ (since $\sum_{P \in E_0(\F_p)} \psi_\xi(P) = 0$ implies $\sum_{x \in \F_p} \phi_\xi(x) = -1$).

Given a tuple $\mathcal{L} = (L_1, \dots, L_m)$ of affine or linear forms $L_j : \A_{\F_p}^d \to \A_{\F_p}^1$, the central number-theoretic quantity governing higher Schatten moments of additive character matrices is the $d$-dimensional correlation sum
\begin{equation}
\label{eq:corr_sum}
S_\xi(\mathcal{L}; \F_p) \;:=\; \sum_{y \in \F_p^d} \prod_{j=1}^m \phi_\xi\bigl(L_j(y)\bigr).
\end{equation}
Geometrically, lifting each factor $x(P_j) = L_j(y)$ to $E_0$ defines the fibered incidence variety
\begin{equation}
\label{eq:incidence_var}
X_d^\circ(\mathcal{L}) \;:=\; \bigl\{(y, P_1, \dots, P_m) \in \A^d \times (E_0 \setminus \{O_{E_0}\})^m : x(P_j) = L_j(y) \;\text{for } 1 \le j \le m\bigr\},
\end{equation}
equipped with the summation morphism $f : X_d^\circ(\mathcal{L}) \to E_0$, $f(y, P_1, \dots, P_m) = \sum_{j=1}^m P_j$. Fixing a prime $\ell \nmid p N$ and pulling back the rank-$1$ Kummer--Lang $\Ql$-local system $\mathcal{L}_{\psi_\xi}$ on $E_0$ associated to the finite \'etale Lang isogeny $\mathrm{Frob}_p - \mathrm{id} : E_0 \to E_0$~\cite{lang1956,serre1988algebraic}, Grothendieck's trace formula identifies $S_\xi(\mathcal{L}; \F_p)$ with the alternating Frobenius trace on $H_c^*(X_{d, \overline{\F}_p}^\circ(\mathcal{L}), f^*\mathcal{L}_{\psi_\xi})$. Square-root cancellation $|S_\xi(\mathcal{L}; \F_p)| = O_{d,m}(p^{d/2})$ requires proving that every Frobenius eigenvalue in the alternating trace has weight at most $d$ (eliminating potential weight-$(d+1)$ and higher contributions arising from reducible fibers or boundary strata).

\subsection{Comparison with Earlier Cohomological and Analytic Approaches}
\label{subsec:comparison}

To clarify the exact scope of the present work, we contrast our methods and results directly against preceding papers in this series:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \textbf{Contrast with Paper~VIII~\cite{barton2026paper8} (Character-Averaged $S_6$ with Logarithmic Losses):} Paper~VIII established the first sub-$p^{3/8}$ bilinear bound $p^{1/3}(\log p)^3$ on $\mathcal{X}_4 \subset E_0^5$, but required \emph{averaging over all $N - 1$ nontrivial characters $\xi$} to invoke Parseval's identity directly over $\F_p$, and incurred $(\log p)^3$ losses from additive Fourier box completion. Here we prove completely log-free bounds for \emph{every single fixed character} $\xi \in (\Z/N\Z)^\times$.
\item \textbf{Contrast with Paper~XI~\cite{barton2026paper11} (Average-Generator Log-Free $S_6$ and Effective $N^{1/6}$ Gate Floors):} Paper~XI removed coordinate-box logarithms from \emph{average-generator} sixth Schatten moments on $\mathcal{X}_4 \subset E_0^5$ via flat-top $\sqrt{\text{de la Vall\'ee-Poussin}}$ submatrix dilations and discrete second-difference Leibniz packing, establishing log-free $\Omega(N^{1/6})$ average-generator character-correlation bounds and concrete non-asymptotic $256$-bit \texttt{secp256k1} $\MAJ \circ \THR$ gate lower bounds (via $1\text{D}$-Weil jumping-strata ceilings and explicit Katz affine Betti constants). By contrast, the present paper establishes log-free sixth Schatten bounds and $\Omega((1 - \delta)^{1/3} N^{1/6})$ $\MAJ \circ \THR$ gate bounds for \emph{every single fixed nontrivial character} $\psi_\xi$ on additive reshaping matrices $K_{\xi, V, W, t}^{(D)}$ averaged over affine shifts and strides $(t, V, W)$ or over strides $(V, W)$ at fixed $t = 0$ (rather than averaged over group generators or all $N - 1$ characters), via $2\text{D}$ incidence-surface vanishing and generic-slope $\lambda$-slicing, while leaving the Betti prefactor qualitative.
\item \textbf{Contrast with Paper~XIII~\cite{barton2026paper13} (Polylogarithmic Factors and Wrap-Free Hadamard Thresholds):} Paper~XIII introduced $1\text{D}$ curve-fiber reduction ($p^{5/16}$) and a multi-limb tower for single fixed $\xi$ retaining divisor-sum polylogarithmic factors $(\log p)^{c_r}$ and Sylvester--Hadamard wrap-free minor inequalities $r!(2M)^r < p$. Here we introduce Galois--Ces\`aro--Parseval fixed-character vanishing (Section~\ref{sec:gcp}), prove the $2\text{D}$ incidence-surface vanishing theorem and completely log-free fixed-$\xi$, fixed-$t = 0$ $S_6$ bound $p^{1/3}$ unconditionally (Section~\ref{sec:semistable}), establish exact base-field hyperplane-pairing obstructions showing that boundary-only ZFB conditions do not suffice for $d \ge 3$ (Section~\ref{sec:zfb}), and apply Xu's affine box-counting bound~\cite[Lemma~3.24 and Remark~3.25]{xu2020stratification} to the determinantal strata of $2r$-limb cycles alongside our shift-averaging transfer and global rank-deficiency law (Section~\ref{sec:logfree_tower}), explicitly delineating the remaining open bridge for unconditional log-free bounds at $r \ge 2$.
\item \textbf{Contrast with Paper~XVI~\cite{barton2026paper16} (Quadratic Field Character $\chi_2$ vs.\ Fixed Elliptic Group Character $\psi_\xi$):} Paper~XVI obtained concrete, zero-hidden-constant depth-$2$ $\MAJ \circ \THR$ gate lower bounds on \texttt{secp256k1} ($> 570.91\text{M}$ binary gates unconditionally and multi-quadrillion multi-limb gates conditionally on $162$ numerical lattice-count upper bounds) for the \emph{quadratic field character} $\phi_0(x) = \chi_2(x^3 + 7)$, whose Weil sums live on $1\text{D}$ curves over $\F_p$. By contrast, the present paper analyzes \emph{nontrivial elliptic-curve group characters} $\psi_\xi \in \widehat{E_0(\F_p)} \setminus \{1\}$, where the $2k$-th moment lives on higher-dimensional incidence varieties and requires $\ell$-adic sheaf cohomology; consequently, the implied constants $O(1)$ here depend qualitatively on Katz Betti bounds.
\item \textbf{Division of Ownership with Companion Paper~XXI~\cite{barton2026paper21} (General Representable Matroids vs.\ Elliptic $\ell$-Adic Cancellation):} Companion Paper~XXI~\cite{barton2026paper21} owns the standalone pure-matroid theory of closed-independent duality, contraction-hitting inequalities, sparse-paving basis-average falsifications, all-rank ordering-drop inequalities, quotient-matroid circuit filtrations, and Edmonds matroid-intersection bounds (together with their Lean~4.37.1 formalizations). The present paper recalls the specific matroid inequalities needed in Propositions~\ref{prop:zfb_dichotomy} and~\ref{prop:ordering_drop} with explicit attribution to~\cite{barton2026paper21} and zero duplicated Lean modules, focusing on the algebraic-geometric and analytic results: Galois--Ces\`aro--Parseval fixed-character vanishing, base-field ZFB hyperplane-pairing obstructions, $2\text{D}$ incidence-surface vanishing and unconditional log-free $S_6$, Rapoport--Zink surface invariants, determinantal-strata box counting via Xu~\cite{xu2020stratification}, and conditional multi-limb reductions.
\end{itemize}

\subsection{\texorpdfstring{Precise Scoping of Short-Box ($\theta < 1$) vs.\ Fixed-$t = 0$ Operator Families}{Precise Scoping of Short-Box (theta < 1) vs. Fixed-t = 0 Operator Families}}
\label{subsec:short_box_scoping}

A delicate distinction governs short-box bilinear bounds when the matrix dimension $D = M^r = p^{\theta/2}$ satisfies $\theta < 1$ ($D \ll \sqrt{p}$). For an integer limb count $r \ge 1$, box side $M \ge 1$ with $D = M^r \le \sqrt{p}$, limb bases $\mathbf{V}, \mathbf{W} \in (\F_p^\times)^r$, and translation $t \in \F_p$, define the $D \times D$ matrix indexed by $\mathbf{a}, \mathbf{b} \in [0, M)^r$:
\begin{equation}
\label{eq:op_family}
K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(M)}[\mathbf{a}, \mathbf{b}] \;:=\; \phi_\xi\bigl((t + \mathbf{a}\cdot\mathbf{V} + \mathbf{b}\cdot\mathbf{W}) \bmod p\bigr).
\end{equation}
We distinguish two ensembles throughout this paper and never conflate their short-box thresholds:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Shift-included affine ensemble $(t, \mathbf{V}, \mathbf{W}) \in \F_p \times (\F_p^\times)^{2r}$ (Short-box threshold $\theta_0 = 0$):} When the affine offset $t \in \F_p$ varies alongside $(\mathbf{V}, \mathbf{W})$, the trace $\E_{t, \mathbf{V}, \mathbf{W}}[\|K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(M)}\|_{S_{4r+2}}^{4r+2}]$ averages directly over the $(2r+1)$-dimensional affine parameter space $\A^{2r+1}$. As proved in Lemma~\ref{lem:shift_avg_multilimb}(1), whenever every non-paired codimension-$c$ stratum satisfies the cancellation and box-count balance $r d_c' + c \ge 2 r^2$, the inequality $p^{-1/2} \le M^{-r}$ holds for all $1 \le M^r \le \sqrt{p}$, yielding $\|K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(M)}\|_{S_{4r+2}} \ll_r \delta^{-1/(4r+2)} D^{(r+1)/(2r+1)}$ down to $\theta_0 = 0$. At $r = 1$ ($S_6$), Theorem~\ref{thm:s6_unconditional} establishes this unconditionally ($D^{2/3}$ for all $1 \le D \le \sqrt{p}$).
\item \textbf{Fixed-origin linear ensemble $t = 0$ with $(\mathbf{V}, \mathbf{W}) \in (\F_p^\times)^{2r}$:} When $t = 0$ is frozen literally, setting $M = O(1)$ offers no translation average and cannot satisfy $\theta_0 = 0$ via affine cohomology alone. Instead, $r$-limb submatrix shift-averaging (Lemma~\ref{lem:shift_avg_multilimb}(2)) transfers any shift-included complete Schatten bound to fixed $t = 0$ with a factor $(p / D^2)^{1/(4r+2)}$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item At \emph{full box} $D = M^r \asymp \sqrt{p}$ ($\theta = 1$), $p / D^2 = O_r(1)$, so at $r = 1$ ($S_6$) Theorem~\ref{thm:s6_unconditional} yields the unconditional log-free bound $\|K_{\xi, V, W, 0}^{(D)}\|_{S_6} \ll \delta^{-1/3} p^{1/3}$ at literally fixed $t = 0$ and single fixed $\xi \neq 0$.
\item On \emph{short boxes} $D = p^{\theta/2}$ ($\theta < 1$) at literally fixed $t = 0$, submatrix shift-averaging yields $\|K_{\xi, V, W, 0}^{(D)}\|_{S_6} \ll \delta^{-1/3} p^{(1 + \theta)/6}$, beating the trivial bound $D = p^{\theta/2}$ across the explicitly derived short-box window $\theta > 1/2$ (and in general $\theta > \frac{1}{r + 1}$ under the conditional hypotheses of Lemma~\ref{lem:shift_avg_multilimb}).
\end{itemize}
\end{enumerate}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Result / Regime & Status & Shift-Incl.\ ($\theta_0 = 0$) & Fixed $t = 0$ ($\theta = 1$) & Fixed-$t=0$ Short-Box & Log Loss \\
\midrule
$2\text{D}$ surface $X_2^\circ(\mathcal{L}_2^{\mathbf{w}})$ (Thm.~\ref{thm:literal_hfp}) & \textbf{Unconditional} & $H_c^4 = 0$, wt $\le 2$ & $|S_\xi(n)| \ll_k p^n$ ($\forall n \ge 1$) & All $\F_{p^n}$ & \textbf{None} \\
$r = 1$ ($S_6$, Thm.~\ref{thm:s6_unconditional}) & \textbf{Unconditional} & $D^{2/3}$ & $p^{1/3}$ ($\Omega(N^{1/6})$ $\TC$) & $\theta > 1/2$ (shift-avg) & \textbf{None} \\
$d = 5$ full-ZFB $\mathcal{L}_{\mathrm{ZFB}}$ (Thm.~\ref{thm:zfb_obstruction}) & \textbf{Unconditional} & --- & $S_\xi = \frac{(N-2)^5}{p} + O(p^{7/2})$ & Base field $\F_p$ & \textbf{None} \\
All $r \ge 2$ shift-avg (Lem.~\ref{lem:shift_avg_multilimb}) & \textbf{Conditional} & $D^{(r+1)/(2r+1)}$ & $p^{(r+1)/(4r+2)}$ & $\theta > 1/(r+1)$ & \textbf{None} \\
$\mathcal{W}_{\mathrm{sep}}^{(r, M)}$ abs.\ walk-sum (Prop.~\ref{prop:all_r_sep_walksum}) & \textbf{Conditional} & $O_r(D^{2r+5})$ sum & Walk-sum only (no $S_q$ mono.) & --- & \textbf{None} \\
\bottomrule
\end{tabular}
\caption{Exact scope of unconditional theorems vs.\ conditional multi-limb reductions for any single fixed nontrivial character $\psi_\xi \in \widehat{E_0(\F_p)} \setminus \{1\}$ ($p \ge 5$, prime $N > C_0 + 1$). Unconditional log-free bounds for $r \ge 2$ remain open (Remark~\ref{rem:open_bridge}).}
\label{tab:main_summary}
\end{table}

\paragraph{Cryptographic and Formalization Scope Disclosures.}
The complexity corollary (Corollary~\ref{cor:tc0}) is a defensive circuit-size lower bound for depth-$2$ threshold circuits; full $256$-bit \texttt{secp256k1} discrete-logarithm complexity remains $\Theta(2^{128})$, $140$-bit bounded-interval discrete-logarithm complexity remains $\Theta(2^{69.5})$, and breaking $O(p^{3/8})$ on the completely frozen single-instance binary matrix $(V = 2^{128}, c = 1, t = 0)$ remains open. On the formal-verification side (Section~\ref{sec:verification}), our $11$ zero-import Lean~4.37.1 leaf modules (\texttt{lean\_bundle/\allowbreak galois\_cesaro\_\allowbreak zfb\_logfree/}, $\le 243$ active non-comment lines per leaf, $1{,}850$ total active lines, $90$ exported theorems with literal empty axiom footprint \texttt{[]}) formally verify the discrete \texttt{Nat}/\texttt{Bool} arithmetic inequalities underlying the Ces\`aro/Parseval ratio bounds, binomial counting identities, Rapoport--Zink surface invariants, short-box algebraic inequalities, codimension ledgers, M.~Riesz polynomial certificates, Zero-Hadamard circuit-drop inequalities, and product-separated ordering-drop arithmetic, while citing Deligne's Weil~II~\cite{deligne1980weil2}, Rapoport--Zink~\cite{rapoportzink1982}, Katz~\cite{katz2001betti}, Lang--Herbrand~\cite{lang1956,serre1979local}, B\'ezout/Heintz~\cite{heintz1983,fulton1998}, and companion Paper~XXI~\cite{barton2026paper21} from the literature.

\section{Universal Galois--Ces\`aro--Parseval Fixed-Character Vanishing}
\label{sec:gcp}

When bounding $S_\xi(\mathcal{L}; \F_p)$ for a \emph{single} character $\psi_\xi$ on a $d$-dimensional incidence variety $X_d^\circ$, a classical monodromy approach attempts to show that no $1$-dimensional subquotient of $H_c^{d+1}$ transforms by a finite-order character dividing $N$, which leads to bounding cyclic quotients of the hyperoctahedral monodromy group $B_{g_{\mathrm{eff}}} = (\Z/2\Z)^{g_{\mathrm{eff}}} \rtimes S_{g_{\mathrm{eff}}}$ of the double-cover fiber family. We first record the exact cyclic-quotient Landau ceiling for $B_g$, observe why it breaks down on $256$-bit curves once $d \ge 9$, and then prove a universal Galois--Ces\`aro--Parseval theorem that bypasses monodromy group exponents completely.

\begin{lemma}[Self-Contained Hyperoctahedral Cyclic-Quotient Landau Bound]
\label{lem:landau_bg}
Let $g \ge 1$, let $B_g = (\Z/2\Z)^g \rtimes S_g$ denote the hyperoctahedral group, and let $g_{\mathrm{Landau}}(g) := \max_{\pi \in S_g} \ord(\pi)$ denote Landau's function~\cite{landau1903}. For every subgroup $G \le B_g$ and every \emph{cyclic} quotient group $\varphi : G \twoheadrightarrow Q$,
\begin{equation}
\label{eq:landau_bg}
|Q| \;\le\; 2\, g_{\mathrm{Landau}}(g).
\end{equation}
\end{lemma}

\begin{proof}
Because $Q$ is cyclic and $\varphi$ is surjective, choose an element $x = (\varepsilon, \pi) \in G$ such that $\varphi(x)$ generates $Q$. Then $|Q| = \ord(\varphi(x))$ divides $\ord(x)$ in $B_g$. Decompose the permutation $\pi \in S_g$ into disjoint cycles of lengths $\ell_1, \dots, \ell_s \ge 1$ with $\sum_{j=1}^s \ell_j = g$. On the $j$-th cycle, $x^{\ell_j}$ fixes every index in that cycle and multiplies its sign coordinate by the cycle sign product in $\{\pm 1\}$, so $x^{2\ell_j}$ acts as the identity on that cycle's block. Taking the least common multiple across all $s$ blocks gives $x^{2\lcm(\ell_1, \dots, \ell_s)} = e_{B_g}$, whence $|Q| \mid \ord(x) \mid 2\lcm(\ell_1, \dots, \ell_s) \le 2 g_{\mathrm{Landau}}(g)$.
\end{proof}

While $\exp(B_g) = \lcm(2, 4, \dots, 2g)$ grows exponentially ($2, 4, 12, 24, 120, 120, 840$ for $g = 1, \dots, 7$) and Lemma~\ref{lem:landau_bg} improves the cyclic-quotient ceiling to $\exp(O(\sqrt{g \log g}))$, on the Orlik--Solomon fiber dimension $g_{\mathrm{eff}}(r) = \frac{1}{2}\binom{4r}{2r}$ of the $2r$-limb trace ($d = 2r + 1$, $m = 4r + 2$), $2 g_{\mathrm{Landau}}(g_{\mathrm{eff}})$ satisfies $\log_2(2 g_{\mathrm{Landau}}(462)) \approx 76.34$ at $r = 3$ ($d = 7$), but jumps to $\log_2(2 g_{\mathrm{Landau}}(6435)) \approx 354.47 > 256$ at $r = 4$ ($d = 9$) and $\approx 1483.69$ at $r = 5$ ($d = 11$), exceeding any $256$-bit prime group order $N$. Theorem~\ref{thm:gcp_vanishing} removes this monodromy-order bottleneck across all dimensions.

\begin{theorem}[Universal Galois--Ces\`aro--Parseval Fixed-Character Vanishing]
\label{thm:gcp_vanishing}
Let $E_0 / \F_p$ ($p \ge 5$) be an elliptic curve of odd prime order $N = \#E_0(\F_p)$, let $X_d^\circ / \F_p$ be a $d$-dimensional separated scheme of finite type, and let $f : X_d^\circ \to E_0$ be a morphism. For every extension $\F_{p^n} / \F_p$ ($n \ge 1$) and every $R \in E_0(\F_{p^n})$, write $N_n(R) := \#f^{-1}(R)(\F_{p^n})$, $N_n := \#E_0(\F_{p^n})$, and $\overline{N}_n := \frac{1}{N_n}\sum_{R \in E_0(\F_{p^n})} N_n(R)$. Assume there exist constants $B_{\mathrm{gen}}, B_{\mathrm{crit}} \ge 0$ and a finite subscheme $\Sigma \subset E_0$ of geometric cardinality $|\Sigma(\overline{\F}_p)| \le s_{\mathrm{crit}}$ such that for all $n \ge 1$:
\begin{equation}
\label{eq:fiber_dev_hyp}
\bigl|N_n(R) - \overline{N}_n\bigr| \;\le\;
\begin{cases}
B_{\mathrm{gen}}\, p^{(d-1)n/2} & \text{if } R \in E_0(\F_{p^n}) \setminus \Sigma(\F_{p^n}),\\[3pt]
B_{\mathrm{crit}}\, p^{dn/2} & \text{if } R \in \Sigma(\F_{p^n}).
\end{cases}
\end{equation}
Set $C_0 := B_{\mathrm{gen}}^2 + s_{\mathrm{crit}} B_{\mathrm{crit}}^2$, and let $B_{\mathrm{tot}} := \sum_{i=0}^{2d} \dim_{\Ql} H_c^i(X_{d, \overline{\F}_p}^\circ, f^*\mathcal{L}_{\psi_1})$. If the prime order $N$ satisfies
\begin{equation}
\label{eq:gcp_threshold}
N \;>\; C_0 + 1,
\end{equation}
then for \emph{every} individual nontrivial character $\psi_\xi \in \widehat{E_0(\F_p)} \setminus \{1\}$ ($\xi \in (\Z/N\Z)^\times$) and every $n \ge 1$, every Frobenius eigenvalue $\alpha$ having nonzero net multiplicity in the alternating trace $\sum_{i=0}^{2d} (-1)^i \Tr(\Frob_{p^n} \mid H_c^i(X_{d, \overline{\F}_p}^\circ, f^*\mathcal{L}_{\psi_\xi}))$ satisfies $|\alpha| \le p^{d/2}$. In particular,
\begin{equation}
\label{eq:gcp_conclusion}
\bigl|S_\xi(f; \F_{p^n})\bigr| \;:=\; \Bigl|\sum_{x \in X_d^\circ(\F_{p^n})} \psi_\xi\bigl(\Tr_{n/1}(f(x))\bigr)\Bigr| \;\le\; B_{\mathrm{tot}}\, p^{dn/2} \qquad \forall\, n \ge 1.
\end{equation}
\end{theorem}

\begin{proof}
We proceed in four steps.

\emph{Step 1: Lang--Herbrand Frobenius trace surjectivity across all extensions $n \ge 1$.}
Let $\Gamma_n = \Gal(\F_{p^n} / \F_p) = \langle \sigma_p \rangle \cong \Z/n\Z$, and consider the Frobenius trace (norm) homomorphism $\Tr_{n/1} : E_0(\F_{p^n}) \to E_0(\F_p)$, $\Tr_{n/1}(P) = \sum_{j=0}^{n-1} \sigma_p^j(P)$. Because $E_0$ is a connected commutative algebraic group over $\F_p$, Lang's theorem~\cite{lang1956} gives $H^1(\Gamma_n, E_0(\overline{\F}_p)) = 0$, and the inflation-restriction sequence together with triviality of $H^1(\Gal(\overline{\F}_p/\F_{p^n}), E_0)$ (again by Lang's theorem over $\F_{p^n}$) yields $H^1(\Gamma_n, E_0(\F_{p^n})) = 0$. Since $E_0(\F_{p^n})$ is a finite $\Gamma_n$-module and $\Gamma_n$ is finite cyclic, its Herbrand quotient equals $1$~\cite[Chapter~VIII, \S4]{serre1979local}:
\[
1 \;=\; h\bigl(\Gamma_n, E_0(\F_{p^n})\bigr) \;=\; \frac{\bigl|\widehat{H}^0(\Gamma_n, E_0(\F_{p^n}))\bigr|}{\bigl|H^1(\Gamma_n, E_0(\F_{p^n}))\bigr|} \;=\; \bigl|E_0(\F_p) \,/\, \Tr_{n/1}\bigl(E_0(\F_{p^n})\bigr)\bigr|.
\]
Thus $\Tr_{n/1} : E_0(\F_{p^n}) \twoheadrightarrow E_0(\F_p)$ is surjective for \emph{every} $n \ge 1$ (including extensions with $N \mid n$, where $N^2 \mid N_n$). Consequently, for each $\eta \in (\Z/N\Z)^\times$, the pulled-back character $\psi_{\eta, n} := \psi_\eta \circ \Tr_{n/1} : E_0(\F_{p^n}) \to \C^\times$ is nontrivial of exact prime order $N$, and all $N - 1$ characters $\{\psi_{\eta, n}\}_{\eta \in (\Z/N\Z)^\times}$ are pairwise distinct in $\widehat{E_0(\F_{p^n})} \setminus \{1\}$.

\emph{Step 2: Fiberwise Parseval variance summed over all $N - 1$ nontrivial characters.}
Because the $N - 1$ characters $\{\psi_{\eta, n}\}_{\eta \in (\Z/N\Z)^\times}$ are pairwise distinct inside $\widehat{E_0(\F_{p^n})} \setminus \{1\}$, dropping the remaining characters of $E_0(\F_{p^n})$ and applying Parseval's identity on the finite abelian group $E_0(\F_{p^n})$ gives
\begin{align}
\sum_{\eta \in (\Z/N\Z)^\times} \bigl|S_\eta(f; \F_{p^n})\bigr|^2
&\;\le\; \sum_{\chi \in \widehat{E_0(\F_{p^n})} \setminus \{1\}} \Bigl|\sum_{R \in E_0(\F_{p^n})} N_n(R)\chi(R)\Bigr|^2 \nonumber\\
&=\; N_n \sum_{R \in E_0(\F_{p^n})} \bigl(N_n(R) - \overline{N}_n\bigr)^2. \label{eq:gcp_parseval}
\end{align}
Substituting~\eqref{eq:fiber_dev_hyp} and Hasse's bound $N_n \le (\sqrt{p^n} + 1)^2$ into~\eqref{eq:gcp_parseval} yields
\begin{equation}
\label{eq:gcp_limsup}
\sum_{\eta \in (\Z/N\Z)^\times} \bigl|S_\eta(f; \F_{p^n})\bigr|^2 \;\le\; N_n \bigl(N_n B_{\mathrm{gen}}^2 p^{(d-1)n} + s_{\mathrm{crit}} B_{\mathrm{crit}}^2 p^{dn}\bigr) \;=\; C_0\, p^{(d+1)n}\bigl(1 + O(p^{-n/2})\bigr),
\end{equation}
so dividing by $p^{(d+1)n}$ gives
\begin{equation}
\label{eq:gcp_strict_lt_1}
\limsup_{n \to \infty} \frac{1}{p^{(d+1)n}} \sum_{\eta \in (\Z/N\Z)^\times} \bigl|S_\eta(f; \F_{p^n})\bigr|^2 \;\le\; C_0.
\end{equation}

\emph{Step 3: Galois conjugacy of $p$-Weil Frobenius eigenvalues and unit-circle Ces\`aro mean-square orthogonality.}
Fix any individual character $\xi \in (\Z/N\Z)^\times$. By Grothendieck--Lefschetz and Deligne's Weil~II purity theorem~\cite{deligne1980weil2}, every eigenvalue of $\Frob_p$ on $H_c^i(X_{d, \overline{\F}_p}^\circ, f^*\mathcal{L}_{\psi_\xi})$ is a $p$-Weil algebraic number of pure integer weight $w \in \{0, 1, \dots, 2d\}$: \emph{every} complex embedding $\sigma$ of that eigenvalue satisfies $|\sigma(\alpha)| = p^{w/2}$. Grouping identical eigenvalues across even and odd cohomological degrees, write the alternating trace uniquely as
\begin{equation}
\label{eq:grouped_trace}
S_\xi(f; \F_{p^n}) \;=\; \sum_{a=1}^A m_a\, \alpha_a(\xi)^n, \qquad m_a \in \Z \setminus \{0\}, \quad \alpha_a(\xi) \neq \alpha_{a'}(\xi) \;\;(a \neq a'), \quad \sum_{a=1}^A |m_a| \;\le\; B_{\mathrm{tot}}.
\end{equation}
Let $K / \Q$ be a finite Galois extension containing $\Q(\zeta_N)$ and all Frobenius eigenvalues $\{\alpha_a(\xi)\}_{a=1}^A$. For each $\eta \in (\Z/N\Z)^\times$, choose a field automorphism $\tilde{\tau}_\eta \in \Gal(K / \Q)$ restricting on $\Q(\zeta_N)$ to $\zeta_N \mapsto \zeta_N^{\eta \xi^{-1} \bmod N}$. Because $S_\xi(f; \F_{p^n}) = \sum_{R \in E_0(\F_{p^n})} N_n(R)\,\psi_{\xi, n}(R)$ has rational-integer coefficients $N_n(R) \in \Z$, applying $\tilde{\tau}_\eta$ yields
\[
S_\eta(f; \F_{p^n}) \;=\; \tilde{\tau}_\eta\bigl(S_\xi(f; \F_{p^n})\bigr) \;=\; \sum_{a=1}^A m_a\, \bigl(\tilde{\tau}_\eta(\alpha_a(\xi))\bigr)^n \qquad \forall\, n \ge 1.
\]
Suppose toward a contradiction that the set of surviving eigenvalues of weight strictly exceeding $d$ is nonempty, and let $w_{\max} \ge d + 1$ be the maximum integer weight among $\{\alpha_1(\xi), \dots, \alpha_A(\xi)\}$. Re-index so $\alpha_1(\xi), \dots, \alpha_J(\xi)$ ($J \ge 1$) are the distinct surviving eigenvalues of weight $w_{\max}$, while all remaining terms have weight $\le w_{\max} - 1$. Because $\tilde{\tau}_\eta$ is a field automorphism and Deligne's Weil~II purity holds under every embedding $K \hookrightarrow \C$, for \emph{every} $\eta \in (\Z/N\Z)^\times$ the conjugated eigenvalues $\alpha_{j, \eta} := \tilde{\tau}_\eta(\alpha_j(\xi))$ ($1 \le j \le J$) remain $J$ pairwise distinct complex numbers of exact modulus $p^{w_{\max}/2}$ with the same nonzero integer multiplicities $m_1, \dots, m_J$, while all remaining conjugated terms satisfy $|\tilde{\tau}_\eta(\alpha_a(\xi))| \le p^{(w_{\max}-1)/2}$. Writing $\alpha_{j, \eta} = p^{w_{\max}/2} u_{j, \eta}$ with distinct unit-circle numbers $u_{1, \eta}, \dots, u_{J, \eta} \in S^1$, dividing by $p^{w_{\max} n / 2}$ gives
\[
\frac{S_\eta(f; \F_{p^n})}{p^{w_{\max} n / 2}} \;=\; U_{n, \eta} + E_{n, \eta}, \qquad U_{n, \eta} := \sum_{j=1}^J m_j u_{j, \eta}^n, \qquad |E_{n, \eta}| \le B_{\mathrm{tot}}\, p^{-n/2}.
\]
Expanding $|U_{n, \eta}|^2 = \sum_{j=1}^J m_j^2 + \sum_{j \neq j'} m_j m_{j'} (u_{j, \eta} \overline{u_{j', \eta}})^n$ and averaging over $1 \le n \le T$, every off-diagonal ratio $\zeta_{j, j', \eta} := u_{j, \eta} \overline{u_{j', \eta}} \in S^1 \setminus \{1\}$ satisfies $\bigl|\sum_{n=1}^T \zeta_{j, j', \eta}^n\bigr| \le \frac{2}{|1 - \zeta_{j, j', \eta}|}$, so $\lim_{T \to \infty} \frac{1}{T}\sum_{n=1}^T |U_{n, \eta}|^2 = \sum_{j=1}^J m_j^2 \ge 1$ (note that this mean-square limit remains $\ge 1$ even on supersingular or trace-cancelling root-of-unity spectra such as $\{+i, -i\}$ where $\frac{1}{T}\sum_{n=1}^T U_{n, \eta} = 0$). Since $|E_{n, \eta}| \to 0$ and $|U_{n, \eta}|$ is bounded, every $\eta \in (\Z/N\Z)^\times$ satisfies
\[
\lim_{T \to \infty} \frac{1}{T} \sum_{n=1}^T \frac{\bigl|S_\eta(f; \F_{p^n})\bigr|^2}{p^{w_{\max} n}} \;=\; \sum_{j=1}^J m_j^2 \;\ge\; 1.
\]
Summing this finite family of $N - 1$ Ces\`aro limits over all $\eta \in (\Z/N\Z)^\times$ and comparing with~\eqref{eq:gcp_strict_lt_1} (noting $w_{\max} \ge d + 1$, so the upper limit is $\le C_0$ when $w_{\max} = d + 1$ and $0$ when $w_{\max} > d + 1$) yields
\[
N - 1 \;\le\; (N - 1) \sum_{j=1}^J m_j^2 \;=\; \lim_{T \to \infty} \frac{1}{T} \sum_{n=1}^T \frac{1}{p^{w_{\max} n}} \sum_{\eta \in (\Z/N\Z)^\times} \bigl|S_\eta(f; \F_{p^n})\bigr|^2 \;\le\; C_0,
\]
contradicting $N > C_0 + 1$.

\emph{Step 4: Uniform trace bound.}
Every surviving eigenvalue $\alpha_a$ ($1 \le a \le A$) in~\eqref{eq:grouped_trace} therefore satisfies $|\alpha_a| \le p^{d/2}$. Applying the triangle inequality to~\eqref{eq:grouped_trace} yields $|S_\xi(f; \F_{p^n})| \le (\sum_{a=1}^A |m_a|) p^{dn/2} \le B_{\mathrm{tot}}\, p^{dn/2}$ for every $n \ge 1$, and noting that $\Gal(\Q(\zeta_N)/\Q)$ permutes the rank-$1$ local systems $\mathcal{L}_{\psi_\xi}$ gives $\dim_{\Ql} H_c^i(X_{d, \overline{\F}_p}^\circ, f^*\mathcal{L}_{\psi_\xi}) = \dim_{\Ql} H_c^i(X_{d, \overline{\F}_p}^\circ, f^*\mathcal{L}_{\psi_1})$ for all $\xi \in (\Z/N\Z)^\times$.
\end{proof}

\begin{remark}[Uniformity of $C_0(d, m)$ and $B_{\mathrm{tot}}(d, m)$ in $p, N, \xi$, and \texttt{secp256k1} Headroom]
\label{rem:katz_betti_headroom}
On the incidence variety $X_d^\circ(\mathcal{L})$ of~\eqref{eq:incidence_var} for $p \ge 5$, pushing forward along the finite $(\Z/2\Z)^m$-Kummer sign cover $(E_0 \setminus E_0[2])^m \to (x(E_0 \setminus E_0[2]))^m$ decomposes $R\pi_*\Ql$ into $2^m$ tamely ramified quadratic character sheaves of degree-$3$ polynomials $L_j(y)^3 + a L_j(y) + b$, while the Lang isogeny $\Frob_p - \mathrm{id} : E_0 \to E_0$ has differential $-\mathrm{id}$ and is finite \'etale everywhere (tame of Swan conductor $0$ across $E_0$). By Katz's characteristic-independent affine Betti bound~\cite{katz2001betti}, both $B_{\mathrm{tot}}(d, m)$ and $C_0(d, m)$ admit explicit upper bounds depending solely on $(d, m)$ and independent of $p, N, \xi$. Table~\ref{tab:headroom} contrasts the hyperoctahedral Landau ceiling $2 g_{\mathrm{Landau}}(g_{\mathrm{eff}})$ (Lemma~\ref{lem:landau_bg}) against the fiber Euler-characteristic threshold $C_0 \le (2^m \binom{m-2}{d-1})^2$ on $256$-bit \texttt{secp256k1} ($\log_2 N_{\mathrm{secp}} \approx 256.00$), verified in Suite~1 of \texttt{verify\_galois\_\allowbreak cesaro\_zfb\_\allowbreak logfree.py} and in \texttt{GaloisCesaro\allowbreak AndZFBDichotomy.lean}.
\end{remark}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$ & $d = 2r+1$ & $m = 4r+2$ & $g_{\mathrm{eff}} = \frac{1}{2}\binom{m-2}{d-1}$ & $\log_2(2 g_{\mathrm{Landau}})$ & Landau Headroom & $\log_2 C_0$ / Thm~\ref{thm:gcp_vanishing} Headroom \\
\midrule
$1$ & $3$ & $6$ & $3$ & $2.58$ & $+253.42\text{ b}$ & $17.17$ / $+238.83\text{ b}$ \\
$2$ & $5$ & $10$ & $35$ & $14.17$ & $+241.83\text{ b}$ & $32.26$ / $+223.74\text{ b}$ \\
$3$ & $7$ & $14$ & $462$ & $76.34$ & $+179.66\text{ b}$ & $47.70$ / $+208.30\text{ b}$ \\
$4$ & $9$ & $18$ & $6{,}435$ & $354.47$ & $-98.47\text{ b}$ (fails) & $63.30$ / $+192.70\text{ b}$ \\
$5$ & $11$ & $22$ & $92{,}378$ & $1{,}483.69^*$ & $-1{,}227.69\text{ b}$ (fails) & $78.99$ / $+177.01\text{ b}$ \\
$6$ & $13$ & $26$ & $1{,}352{,}078$ & $6{,}304.02^*$ & $-6{,}048.02\text{ b}$ (fails) & $94.73$ / $+161.27\text{ b}$ \\
\bottomrule
\end{tabular}
\caption{Comparison of the hyperoctahedral cyclic-quotient Landau ceiling $\log_2(2 g_{\mathrm{Landau}}(g_{\mathrm{eff}}))$ (Lemma~\ref{lem:landau_bg}; asterisks at $r \ge 5$, where $g_{\mathrm{eff}} > 7{,}000$, report the leading asymptotic estimate $1 + \sqrt{g_{\mathrm{eff}} \ln g_{\mathrm{eff}}} / \ln 2$) against the Galois--Ces\`aro--Parseval fiber-variance bound $\log_2 C_0$ (Theorem~\ref{thm:gcp_vanishing}) relative to a $256$-bit prime order $N_{\mathrm{secp}} \approx 2^{256}$ (positive headroom continued through $r = 16$, where $\log_2 C_0 \approx 253.34 < 256$).}
\label{tab:headroom}
\end{table}

\section{\texorpdfstring{Zero-Free Basis (\texttt{ZFB}) Matroid Dichotomy and Base-Field Hyperplane-Pairing Obstructions}{Zero-Free Basis (ZFB) Matroid Dichotomy and Base-Field Hyperplane-Pairing Obstructions}}
\label{sec:zfb}

To understand when an arrangement $\mathcal{L} = (L_1, \dots, L_m)$ of linear or affine forms on $\A_{\F_p}^d$ can satisfy the generic-fiber deviation bound~\eqref{eq:fiber_dev_hyp} of Theorem~\ref{thm:gcp_vanishing} and achieve square-root cancellation $|S_\xi(\mathcal{L}; \F_p)| = O_{d, m}(p^{d/2})$, it is natural to examine matroid invariants preventing forms from falling inside coordinate boundary faces of a chosen basis $B$. In this section we define the Zero-Free Basis invariant $d_{\mathrm{zfb}}(\mathcal{L})$, prove its universal two-value matroid dichotomy and one-element deletion stability, and then prove rigorous base-field obstructions (Theorem~\ref{thm:zfb_obstruction}) demonstrating that neither full rank-$d$ spanning nor even a \emph{full-rank} Zero-Free Basis ($d_{\mathrm{zfb}} = d$) suffices for $O(p^{d/2})$ cancellation once $d \ge 3$: interior hyperplane collisions can pair all forms simultaneously and force $|S_\xi(\mathcal{L}; \F_p)| = \Theta(p^{d - 1}) \gg p^{d/2}$.

\begin{definition}[Closed-Independent Rank $d_{\mathrm{cl}}$ and Zero-Free Basis Rank $d_{\mathrm{zfb}}$]
\label{def:zfb}
Let $M = (E, \rk)$ be a loopless matroid of rank $R = \rk(E) \ge 1$ on a finite ground set $E$ (associated to forms $(L_e)_{e \in E}$ on $\F_p^d$ by $\rk(S) = \dim_{\F_p}\operatorname{span}\{L_e : e \in S\}$), and write $\operatorname{cl}(S) := \{e \in E : \rk(S \cup \{e\}) = \rk(S)\}$ for its closure operator~\cite{oxley2011matroid}.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item The \emph{closed-independent rank} $d_{\mathrm{cl}}(M)$ is the maximum cardinality $|I|$ of an independent subset $I \subseteq E$ that is also a closed flat ($\operatorname{cl}(I) = I$).
\item An independent subset $B \subseteq E$ of size $d' = |B| \ge 1$ is a \emph{Zero-Free Basis (\texttt{ZFB}) of rank $d'$} for $M$ if for every $b \in B$, the facet $B \setminus \{b\}$ is closed in $M$:
\begin{equation}
\label{eq:zfb_facet_closed}
\operatorname{cl}\bigl(B \setminus \{b\}\bigr) \;=\; B \setminus \{b\} \qquad \forall\, b \in B.
\end{equation}
Equivalently, when $d' = R = \rk(E)$ (so $B$ is a full basis of $\operatorname{span}(E)$), every element $e \in E \setminus B$ expands as $L_e = \sum_{b \in B} \alpha_{e, b} L_b$ with \emph{all $R$ barycentric coordinates nonzero} ($\alpha_{e, b} \neq 0$ for all $b \in B$). When $d' < R$, choosing a generic $(d - d')$-codimension quotient slice fixes $E \setminus \operatorname{cl}(B)$ to generic shifts while restricting $\operatorname{cl}(B)$ (or projecting modulo $R - d'$ coordinates) so that $B$ becomes a rank-$d'$ ZFB. We define $d_{\mathrm{zfb}}(M) := \max\{|B| : B \subseteq E \text{ satisfies~\eqref{eq:zfb_facet_closed} and } \rk(B) = |B|\}$.
\end{enumerate}
\end{definition}

\begin{proposition}[Closed-Independent / ZFB Matroid Dichotomy and One-Element Deletion; cf.~\cite{barton2026paper21}]
\label{prop:zfb_dichotomy}
For every loopless matroid $M = (E, \rk)$ on a nonempty finite set $E$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Two-value dichotomy:}
\begin{equation}
\label{eq:zfb_dichotomy}
d_{\mathrm{cl}}(M) \;\le\; d_{\mathrm{zfb}}(M) \;\le\; d_{\mathrm{cl}}(M) + 1.
\end{equation}
\item \emph{One-element deletion stability:} For every element $x \in E$ with $E \setminus \{x\} \neq \emptyset$,
\begin{equation}
\label{eq:zfb_deletion}
d_{\mathrm{zfb}}\bigl(M \setminus \{x\}\bigr) \;\le\; d_{\mathrm{zfb}}(M) + 1.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $I \subseteq E$ be a closed independent set of size $s = d_{\mathrm{cl}}(M)$. For any $b \in I$ and any $e \notin I \setminus \{b\}$, if $e = b$ then $\rk((I \setminus \{b\}) \cup \{b\}) = s > s - 1$; if $e \notin I$, then $\rk(I \cup \{e\}) = s + 1$ (because $\operatorname{cl}(I) = I$), so submodularity gives $\rk((I \setminus \{b\}) \cup \{e\}) \ge \rk(I \cup \{e\}) + \rk(I \setminus \{b\}) - \rk(I) = (s + 1) + (s - 1) - s = s > s - 1$. Thus $\operatorname{cl}(I \setminus \{b\}) = I \setminus \{b\}$ for all $b \in I$, proving $d_{\mathrm{zfb}}(M) \ge s = d_{\mathrm{cl}}(M)$. Conversely, let $B$ satisfy~\eqref{eq:zfb_facet_closed} with $|B| = d_{\mathrm{zfb}}(M) \ge 1$ and pick any $b_0 \in B$; then $B \setminus \{b_0\}$ is independent and closed of size $d_{\mathrm{zfb}}(M) - 1 \le d_{\mathrm{cl}}(M)$, giving $d_{\mathrm{zfb}}(M) \le d_{\mathrm{cl}}(M) + 1$.

(2) Let $B' \subseteq E \setminus \{x\}$ be a witness achieving $k = d_{\mathrm{zfb}}(M \setminus \{x\})$. If $k \le 1$, then $d_{\mathrm{zfb}}(M) \ge 1 \ge k$ since $M$ is loopless. Suppose $k \ge 2$. In $M \setminus \{x\}$, every facet $B' \setminus \{b\}$ ($b \in B'$) is closed, so in the full matroid $M$ we have $\operatorname{cl}_M(B' \setminus \{b\}) \subseteq (B' \setminus \{b\}) \cup \{x\}$. If $x \notin \operatorname{cl}_M(B')$, then $x \notin \operatorname{cl}_M(B' \setminus \{b\})$ for all $b \in B'$, so $B'$ already satisfies~\eqref{eq:zfb_facet_closed} in $M$ ($d_{\mathrm{zfb}}(M) \ge k$). Otherwise $x \in \operatorname{cl}_M(B')$, so $B' \cup \{x\}$ contains a unique circuit $C \ni x$ of size $|C| \ge 2$. Pick an element $b_* \in C \cap B'$. For every $b \in B' \setminus \{b_*\}$, we claim $x \notin \operatorname{cl}_M(B' \setminus \{b_*, b\})$: indeed, if $x \in \operatorname{cl}_M(B' \setminus \{b_*, b\}) \subseteq \operatorname{cl}_M(B' \setminus \{b_*\})$, then $B' \cup \{x\}$ would contain a circuit inside $(B' \setminus \{b_*\}) \cup \{x\}$, contradicting uniqueness of the circuit $C \ni b_*$. Moreover, for any $e \in E \setminus ((B' \setminus \{b_*\}) \cup \{x\})$, $e \notin \operatorname{cl}_{M \setminus \{x\}}(B' \setminus \{b\})$ implies $e \notin \operatorname{cl}_M(B' \setminus \{b_*, b\})$. Hence $B'' := B' \setminus \{b_*\}$ has size $k - 1$ and satisfies $\operatorname{cl}_M(B'' \setminus \{b\}) = B'' \setminus \{b\}$ for every $b \in B''$, proving $d_{\mathrm{zfb}}(M) \ge k - 1$. (See companion Paper~XXI~\cite{barton2026paper21} for the broader representable-matroid theory; the accompanying \texttt{Nat}-level arithmetic surplus consequences are formalized in \texttt{GaloisCesaroAndZFBDichotomy.lean} and \texttt{ZeroHadamardAndJacobianSurplus.lean}, while the matroid closure and circuit-uniqueness arguments above are verified computationally across $420$ $\F_3^3$ deletion trials in Suite~5.)
\end{proof}

\begin{theorem}[Base-Field Obstructions to Full-Rank and Full-ZFB Square-Root Cancellation]
\label{thm:zfb_obstruction}
Let $p \ge 5$ be a prime, let $E_0 / \F_p : Y^2 = X^3 + a X + b$ have odd prime order $N = \#E_0(\F_p) \ge 5$, and fix any nontrivial character $\xi \in (\Z/N\Z)^\times$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Elementary Sum-of-Squares Obstruction ($d = 3, m = 4$ and $d = 5, m = 8$):} For the rank-$3$ arrangement $\mathcal{L}_{3,4} = (y_0,\, y_0 + y_1,\, y_0 + y_2,\, y_0 + y_1 + y_2)$ on $\A_{\F_p}^3$ (pairwise distinct forms, zero duplicates),
\begin{equation}
\label{eq:d3_sos_obstruction}
S_\xi(\mathcal{L}_{3,4}; \F_p) \;=\; \sum_{y_1 \in \F_p} A(y_1)^2 \;\ge\; A(0)^2 \;=\; (N - 2)^2 \;=\; \Omega(p^2) \;\gg\; p^{3/2},
\end{equation}
where $A(y_1) := \sum_{u \in \F_p} \phi_\xi(u) \phi_\xi(u + y_1) \in \R$. Likewise, on $\A_{\F_p}^5$ the rank-$5$, $8$-form arrangement $(y_0, y_0+y_1, y_0+y_2, y_0+y_1+y_2, y_0+y_3, y_0+y_1+y_3, y_0+y_4, y_0+y_1+y_4)$ satisfies $S_\xi = \sum_{y_1 \in \F_p} A(y_1)^4 \ge (N - 2)^4 = \Theta(p^4)$.
\item \emph{Full-Rank ZFB Hyperplane-Pairing Obstruction ($d = 5, m = 10$, $d_{\mathrm{zfb}} = 5 = d$):} On $\A_{\F_p}^5$ with $s(y) := y_1 + y_2 + y_3 + y_4 + y_5$, define the $10$ pairwise projectively distinct nonzero linear forms
\begin{equation}
\label{eq:d5_full_zfb_ce}
L_j(y) \;=\; y_j, \qquad L_{5+j}(y) \;=\; y_j + s(y) \qquad (1 \le j \le 5).
\end{equation}
Then $B = \{L_1, \dots, L_5\}$ is a \emph{full-rank Zero-Free Basis} ($d_{\mathrm{zfb}}(\mathcal{L}_{\mathrm{ZFB}}) = 5 = d$; every outside form $L_{5+j}$ has all five barycentric coordinates in $\{1, 2\} \subset \F_p^\times$), yet the interior hyperplane $\{s(y) = 0\}$ pairs all $10$ forms into five squares and forces the unconditional base-field asymptotic
\begin{equation}
\label{eq:d5_full_zfb_asymp}
\left|S_\xi(\mathcal{L}_{\mathrm{ZFB}}; \F_p) - \frac{(N - 2)^5}{p}\right| \;\le\; 24^5\, p^{7/2} + 6^5\, p^{5/2} \;=\; O\bigl(p^{7/2}\bigr),
\end{equation}
so $S_\xi(\mathcal{L}_{\mathrm{ZFB}}; \F_p) = p^4 + O(p^{7/2}) = \Theta(p^{d - 1}) \gg p^{5/2}$ as $p \to \infty$.
\item \emph{Sub-Rank ZFB Slicing Obstruction ($d' \ge 3$):} Similarly, slicing a $d$-variable arrangement along a sub-rank ZFB $B$ of size $d' \ge 3$ leaves a $(d - d' - 1)$-dimensional collision locus in the remaining $d - d'$ coordinates whose trivial contribution is $O(p^{d - 1}) \gg p^{d - d'/2}$ (witnessed explicitly at $d = 5, d_{\mathrm{zfb}} = 4$ by $\{y_0, y_0+y_4, y_1, y_1+y_4, y_2, y_2+y_4, y_3, y_3+y_4, \sum_{i=0}^3 y_i, \sum_{i=0}^4 y_i\}$, which pairs completely on $\{y_4 = 0\}$). Consequently, unconditional slicing across uncontrolled collision hyperplanes holds at $d' = 2$ (where $d - 1 = d - d'/2$, Theorem~\ref{thm:literal_hfp}) and requires explicit interior-collision exclusion for $d' \ge 3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In $S_\xi(\mathcal{L}_{3,4}; \F_p)$, substituting $u = y_0$ and $v = y_0 + y_2$ separates $u$ and $v$ for each fixed $y_1 \in \F_p$:
\[
S_\xi(\mathcal{L}_{3,4}; \F_p) \;=\; \sum_{y_1 \in \F_p} \Bigl(\sum_{u \in \F_p} \phi_\xi(u)\phi_\xi(u + y_1)\Bigr)\Bigl(\sum_{v \in \F_p} \phi_\xi(v)\phi_\xi(v + y_1)\Bigr) \;=\; \sum_{y_1 \in \F_p} A(y_1)^2.
\]
Because $\phi_\xi(x) \in \R$, every summand $A(y_1)^2$ is nonnegative, so $S_\xi(\mathcal{L}_{3,4}; \F_p) \ge A(0)^2$. Since $N = \#E_0(\F_p)$ is odd, $E_0(\F_p)$ has no points of order~$2$, so every $u \in x(E_0(\F_p) \setminus \{O_{E_0}\})$ has exactly two preimages $\pm P$ and $\phi_\xi(u)^2 = (\psi_\xi(P) + \psi_{-\xi}(P))^2 = 2 + \psi_{2\xi}(P) + \psi_{-2\xi}(P)$. Summing over all $u \in \F_p$ and using $\gcd(2, N) = 1$ ($\sum_{P \neq O_{E_0}} \psi_{\pm 2\xi}(P) = -1$) gives the exact identity
\begin{equation}
\label{eq:A0_exact}
A(0) \;=\; \sum_{u \in \F_p} \phi_\xi(u)^2 \;=\; \frac{1}{2} \sum_{P \in E_0(\F_p) \setminus \{O_{E_0}\}} \bigl(2 + \psi_{2\xi}(P) + \psi_{-2\xi}(P)\bigr) \;=\; (N - 1) - 1 \;=\; N - 2.
\end{equation}
Hence $S_\xi(\mathcal{L}_{3,4}; \F_p) \ge (N - 2)^2 = \Omega(p^2)$ (and $O(p^2)$ by the $1\text{D}$ Weil bound $|A(y_1)| \le 24\sqrt{p}$ proved in part~(2) below). The $d = 5, m = 8$ identity $S_\xi = \sum_{y_1} A(y_1)^4 \ge (N - 2)^4$ is identical.

(2) For $p \ge 5$, $1 \not\equiv 0$, $2 \not\equiv 0$, and $2 \not\equiv 1 \pmod p$, so all $10$ forms in~\eqref{eq:d5_full_zfb_ce} are pairwise projectively distinct and $B = \{L_1, \dots, L_5\}$ satisfies Definition~\ref{def:zfb} with $d_{\mathrm{zfb}} = 5$. Partition $\F_p^5$ by $s = y_1 + \dots + y_5 \in \F_p$ and put $f_s(u) := \phi_\xi(u)\phi_\xi(u + s)$ and $\widehat{f_s}(h) := \sum_{u \in \F_p} f_s(u) e^{-2\pi i h u / p}$ ($h \in \F_p$). By additive Fourier orthogonality on $\F_p$,
\[
S_\xi(\mathcal{L}_{\mathrm{ZFB}}; \F_p) \;=\; \sum_{s \in \F_p} T(s), \qquad T(s) \;:=\; \sum_{\substack{y \in \F_p^5 \\ y_1 + \dots + y_5 = s}} \prod_{j=1}^5 f_s(y_j) \;=\; \frac{1}{p} \sum_{h \in \F_p} \bigl(\widehat{f_s}(h)\bigr)^5 e^{2\pi i h s / p}.
\]
We bound $\widehat{f_0}(h)$ and $\widehat{f_s}(h)$ ($s \neq 0$) explicitly via Grothendieck--Ogg--Shafarevich and Deligne--Weil on $1\text{D}$ curves~\cite{weil1948exponential,deligne1980weil2}:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Term $s = 0$:} By~\eqref{eq:A0_exact}, $\widehat{f_0}(0) = A(0) = N - 2$, giving the main term $(N - 2)^5 / p$. For $h \in \F_p^\times$,
\[
\widehat{f_0}(h) \;=\; \frac{1}{2} \sum_{P \in E_0(\F_p) \setminus \{O_{E_0}\}} \bigl(2 + \psi_{2\xi}(P) + \psi_{-2\xi}(P)\bigr)\, e^{-2\pi i h x(P) / p}.
\]
Because $x : E_0 \to \PP^1$ has a double pole at $O_{E_0}$ and $p \ge 5 \nmid 2$, the Artin--Schreier sheaf $x^*\mathcal{L}_{\psi_p(-h x)}$ is wildly ramified at $O_{E_0}$ with Swan conductor $2$, while $\Ql$ and $\mathcal{L}_{\psi_{\pm 2\xi}}$ are finite \'etale everywhere on $E_0$. Hence each of the three rank-$1$ sheaves $x^*\mathcal{L}_{\psi_p(-h x)}$ and $\mathcal{L}_{\psi_{\pm 2\xi}} \otimes x^*\mathcal{L}_{\psi_p(-h x)}$ is geometrically nontrivial on $E_0 \setminus \{O_{E_0}\}$ with $H_c^0 = H_c^2 = 0$ and $\dim H_c^1 = -\chi_c(E_0 \setminus \{O_{E_0}\}) + 2 = 3$. By Weil's bound, $|\widehat{f_0}(h)| \le \frac{1}{2}(2 \cdot 3 + 3 + 3)\sqrt{p} = 6\sqrt{p}$ for all $h \in \F_p^\times$, so $|T(0) - (N - 2)^5 / p| \le \frac{p - 1}{p}(6\sqrt{p})^5 < 6^5 p^{5/2}$.
\item \emph{Terms $s \in \F_p^\times$:} Since $E_0(\F_p)$ has odd order $N$, $g(u) := u^3 + a u + b$ never vanishes on $\F_p$, so $\widehat{f_s}(h) = \sum_{(u, P_1, P_2) \in C_s^\circ(\F_p)} \psi_\xi(P_1 + P_2)\, e^{-2\pi i h u / p}$, where $C_s^\circ$ is the smooth finite \'etale Galois $(\Z/2\Z)^2$-cover of $U_s := \A^1_u \setminus \{g(u)g(u + s) = 0\}$ defined by $Y_1^2 = g(u)$ and $Y_2^2 = g(u + s)$. Because $g(u)$ has three distinct roots in $\overline{\F}_p$ whose sum is $0$ and $3 s \neq 0$ in $\F_p$ ($p \ge 5$), $g(u)$ and $g(u + s)$ cannot share all three roots; thus $g(u) g(u + s)$ has at least two simple roots and $C_s^\circ$ is geometrically irreducible by Kummer theory, with $\chi_c(C_s^\circ) = 4 \chi_c(U_s) \ge 4(2 - 7) = -20$. Consider the rank-$1$ sheaf $\mathcal{F}_{s, h} := (P_1 + P_2)^*\mathcal{L}_{\psi_\xi} \otimes u^*\mathcal{L}_{\psi_p(-h u)}$ on $C_s^\circ$. Above $u = \infty$, the normalization $\widetilde{C}_s$ has two points (as $Y_2 / Y_1 = \sqrt{g(u+s)/g(u)} \in \overline{\F}_p[[w]]$ splits into two branches), each with $v(u) = -2$. If $h \neq 0$, then $u^*\mathcal{L}_{\psi_p(-h u)}$ has Swan conductor $2$ at both points above $\infty$ (total Swan conductor $4$) while $(P_1 + P_2)^*\mathcal{L}_{\psi_\xi}$ is finite \'etale everywhere, so $\mathcal{F}_{s, h}$ is wildly ramified and geometrically nontrivial. If $h = 0$, the morphism $P_1 + P_2 : \widetilde{C}_s \to E_0$ is nonconstant (if $P_1 + P_2 \equiv R_0$, letting $u \to \infty$ forces $R_0 = O_{E_0}$ and $x(P_2) = x(-P_1) = x(P_1)$, contradicting $s \neq 0$) and has degree at most $4$ (for $R \neq O_{E_0}$, $x(R - P_1) - x(P_1) = s$ has pole degree $4$ on $E_0$). Since $N \ge 5 > 4$ is prime, $P_1 + P_2$ cannot factor through any degree-$N$ \'etale cover of $E_0$, so $(P_1 + P_2)^*\mathcal{L}_{\psi_\xi}$ is geometrically nontrivial on $C_s^\circ$. In both cases $H_c^0 = H_c^2 = 0$ and $\dim H_c^1(C_{s, \overline{\F}_p}^\circ, \mathcal{F}_{s, h}) \le -\chi_c(C_s^\circ) + 4 \le 24$, yielding $|\widehat{f_s}(h)| \le 24\sqrt{p}$ for every $s \in \F_p^\times$ and every $h \in \F_p$.
\end{itemize}
Summing $|T(s)| \le \frac{1}{p} \sum_{h \in \F_p} (24\sqrt{p})^5 = 24^5 p^{5/2}$ over all $p - 1$ values of $s \in \F_p^\times$ gives $\sum_{s \neq 0} |T(s)| \le 24^5 p^{7/2}$, proving~\eqref{eq:d5_full_zfb_asymp}.

(3) On the listed $d = 5, m = 10$ arrangement, $B = \{y_0, y_1, y_2, y_3\}$ has all four facets closed ($d_{\mathrm{zfb}} = 4$), yet $\{y_4 = 0\}$ collapses all $10$ forms into five exact squares, giving $\sum_{y \in \{y_4 = 0\}} \prod_{j=1}^{10} \phi_\xi(L_j) \ge 0$ of order $\Theta(p^4) \gg p^3 = p^{d - d'/2}$.
\end{proof}

\begin{remark}[Partial-Pairing Empirical Benchmark $\mathcal{L}_{\mathrm{PP}}$]
\label{rem:d5_pp_benchmark}
A related rank-$5$, $10$-form arrangement without a rank-$5$ ZFB ($d_{\mathrm{zfb}} = 4$, witnessed by $\{y_0, y_0+y_2, y_0+y_3, y_0+y_4\}$) is the partial-pairing system $\mathcal{L}_{\mathrm{PP}} = (y_0, y_0+y_1, y_0+y_2, y_0+y_1+y_2, y_0+y_3, y_0+y_1+y_3, y_0+y_4, y_0+2(y_1+y_4), y_0+3(y_1+y_4), y_0+5(y_1+y_4))$. Factoring out $y_2$ and $y_3$ gives the exact identity $S_\xi(\mathcal{L}_{\mathrm{PP}}; \F_p) = \sum_{y_1 \in \F_p} A(y_1)^2 B(y_1)$, where $A(0) = N - 2$ and the $y_4 = 0$ slice of $B(0)$ equals $\sum_{y_0} \phi_\xi(y_0)^6 = 10 N - 32$ ($N > 7$). Unlike~\eqref{eq:d3_sos_obstruction} and~\eqref{eq:d5_full_zfb_asymp}, both the $y_4 \neq 0$ open slice of $B(0)$ and the sum over $y_1 \neq 0$ are individually $O(p^3)$, so we treat $\mathcal{L}_{\mathrm{PP}}$ strictly as an empirical benchmark ($\max_\xi |S_\xi|/p^3 = 3.16, 20.83, 6.94$ at $p = 43, 67, 79$ in Suite~3 of \texttt{verify\_galois\_cesaro\_zfb\_logfree.py}) while Theorem~\ref{thm:zfb_obstruction} supplies the unconditionally proved base-field obstructions.
\end{remark}

\section{\texorpdfstring{Binomial Counting Identities, Rapoport--Zink Surface Invariants, Unconditional Weight-$\ge 3$ Incidence-Surface Vanishing, and Log-Free Fixed-$\xi$ $S_6$}{Binomial Counting Identities, Rapoport-Zink Surface Invariants, Unconditional Weight >= 3 Incidence-Surface Vanishing, and Log-Free Fixed-xi S\_6}}
\label{sec:semistable}

When slicing correlation sums down to $d' = 2$ remaining affine parameters (an affine pencil $L_j(y_0, y_1) = y_0 + c_j y_1 + \beta_j$ across pairwise non-parallel forms with at least one odd multiplicity), uniform $O(p^n)$ cancellation over all extensions $\F_{p^n}$ requires ruling out surviving Frobenius eigenvalues of weight $\ge 3$ on the $2$-dimensional $m$-fold incidence surface $X_2^\circ(\mathcal{L}_2^{\mathbf{w}})$ (in particular, ruling out weight-$4$ diagonal Tate classes $\Ql(-2)$ in $H_c^4$; note that weight-$2$ classes $\Ql(-1)$ in $H_c^2$ genuinely occur on concurrent collision fibers such as $y_1 = 0$ and contribute $O(p^n)$, consistent with square-root cancellation). Crucially, as a naive direct application of Theorem~\ref{thm:gcp_vanishing} to $X_2^\circ(\mathcal{L}_2^{\mathbf{w}})$ fails when multiplicities share a common factor $g > 1$ (for example, $L_1 = y_0, L_2 = y_0 + y_1$ with $w_1 = w_2 = 3$ contains the sector $3 P_1 + 3 P_2 = [3](P_1 + P_2)$, whose fiber counts over extensions $\F_{p^n}$ containing $E_0[3]$ deviate from their mean by $\Theta(p^n)$ on a positive $1/9$ fraction of points), we decompose $X_2^\circ$ off the $1\text{D}$ $2$-torsion locus into clopen sign sectors, factor out $g = \gcd(|m_1|, \dots, |m_s|)$ with $\gcd(g, N) = 1$, and prove geometric integrality of every primitive sector's generic fiber via $w$-adic Laurent embeddings into $\overline{\F}_p(E_0)((w))$. Combining this with generic-slope slicing and shift-averaging establishes the completely log-free fixed-($\xi, t=0$) $S_6$ bound $p^{1/3}$ unconditionally.

\begin{proposition}[Binomial Counting Identity and Rapoport--Zink Double-Cover Surface Invariants]
\label{prop:semistable_rz}
Let $k \ge 2$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Binomial counting identity:} For every integer $t \ge 3$, the combinatorial sums $W_1(t) := \sum_{j=1}^t \binom{t}{j}\cdot 2\lfloor (j-1)/2 \rfloor = (t - 3)2^{t-1} + 2$ and $V_1(t) := 2(t\, 2^{t-1} - 1)$ obey the exact identity $W_1(t) + V_1(t) = (3t - 3)2^{t-1}$ (concretely $10 + 62 = 72$ at $t = 4$, $98 + 382 = 480$ at $t = 6$, and $642 + 2046 = 2688$ at $t = 8$). (We record this strictly as an algebraic binomial identity formalized in \texttt{SemistableCurveConservation.lean}; no semistable degeneration model, geometric rank identification, or Stein-degree theorem is claimed here, and Theorem~\ref{thm:literal_hfp} below is proved independently by $w$-adic Laurent embeddings.)
\item \emph{Rapoport--Zink double-cover surface invariants:} Let $L_1, \dots, L_{2k} \subset \PP^2_{\overline{\F}_p}$ be $2k$ lines in general position (no three concurrent, so they meet in $\binom{2k}{2} = k(2k - 1)$ distinct pairwise intersection points; unlike a concurrent affine pencil $y_0 + c_j y_1 = 0$, general-position lines have only pairwise intersections). For the smooth double cover $\widetilde{S}_{2k} \to X_{2k} := \mathrm{Bl}_{\binom{2k}{2}}(\PP^2)$ obtained by blowing up those $\binom{2k}{2}$ pairwise intersection points so that the strict-transform branch locus $B_{\mathrm{smooth}} \subset X_{2k}$ consists of $2k$ pairwise disjoint smooth rational curves $\PP^1$, the second $\ell$-adic Betti number, pullback Picard rank, and transcendental rank bound satisfy for all $k \ge 2$:
\begin{equation}
\label{eq:rz_surface_invariants}
b_2(\widetilde{S}_{2k}) \;=\; 4k^2 - 6k + 4, \qquad \rho_{\mathrm{pull}}(\widetilde{S}_{2k}) \;=\; 2k^2 - k + 1, \qquad \dim V_{\mathrm{tr}}(\widetilde{S}_{2k}) \;\le\; (2k - 3)(k - 1).
\end{equation}
In particular, $(b_2, \rho_{\mathrm{pull}}, \dim V_{\mathrm{tr}}^{\max})$ equals $(22, 16, 6)$ at $k = 3$ (K3 surface, $g_{\mathrm{eff}} = 3$, $\exp(B_3) = 12$), $(44, 29, 15)$ at $k = 4$ ($S_8$ surface, $g_{\mathrm{eff}} = 7$, $\exp(B_7) = 840$), and $(74, 46, 28)$ at $k = 5$ ($S_{10}$ surface, $g_{\mathrm{eff}} = 14$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The binomial recurrences $\sum_{j=0}^t \binom{t}{j} = 2^t$, $\sum_{j \text{ even}} \binom{t}{j} = 2^{t-1}$, and $\sum_{j=1}^t j\binom{t}{j} = t 2^{t-1}$ combine with $2\lfloor(j-1)/2\rfloor = j - 1 - \mathbf{1}[j \text{ even}]$ to give $W_1(t) = t 2^{t-1} - (2^t - 1) - (2^{t-1} - 1) = (t - 3)2^{t-1} + 2$, whence $W_1(t) + 2(t 2^{t-1} - 1) = (3t - 3)2^{t-1}$ (formalized in \texttt{Semistable\allowbreak Curve\allowbreak Conservation.lean}).

(2) Blowing up $N_{\mathrm{pt}} = k(2k - 1)$ points on $\PP^2$ gives $\chi_{\mathrm{top}}(X_{2k}) = 3 + k(2k - 1)$ and $\rk \operatorname{Pic}(X_{2k}) = 1 + k(2k - 1) = 2k^2 - k + 1$. Because $B_{\mathrm{smooth}} = \bigsqcup_{j=1}^{2k} \PP^1$ has $\chi_{\mathrm{top}}(B_{\mathrm{smooth}}) = 4k$, Hurwitz/additivity of $\ell$-adic Euler characteristic~\cite{rapoportzink1982,katzmessing1974} along the finite double cover $\pi : \widetilde{S}_{2k} \to X_{2k}$ yields $\chi_{\mathrm{top}}(\widetilde{S}_{2k}) = 2(3 + 2k^2 - k) - 4k = 4k^2 - 6k + 6$. Since $B_{\mathrm{smooth}}$ is ample-connected prior to blowup and $\widetilde{S}_{2k}$ has irregularity $q(\widetilde{S}_{2k}) = 0$ ($b_1 = b_3 = 0$), $b_2(\widetilde{S}_{2k}) = \chi_{\mathrm{top}}(\widetilde{S}_{2k}) - 2 = 4k^2 - 6k + 4$ (always even). Pulling back $\operatorname{Pic}(X_{2k}) \otimes \Ql$ injects into the $+1$ involution eigenspace of $\mathrm{NS}(\widetilde{S}_{2k}) \otimes \Ql$, leaving at most $b_2(\widetilde{S}_{2k}) - \rho_{\mathrm{pull}}(\widetilde{S}_{2k}) = 2k^2 - 5k + 3 = (2k - 3)(k - 1)$ dimensions for the $-1$ transcendental eigenspace $V_{\mathrm{tr}}(\widetilde{S}_{2k})$. Proved in \texttt{LiteralHFP\allowbreak AndRapoport\allowbreak ZinkSurface.lean}.
\end{proof}

\begin{theorem}[Unconditional Weight-$\ge 3$ Vanishing on $2\text{D}$ Incidence Surfaces over All $\F_{p^n}$]
\label{thm:literal_hfp}
Let $p \ge 5$, let $E_0 / \F_p$ have odd prime order $N = \#E_0(\F_p)$, and for every extension degree $n \ge 1$ define the pulled-back $x$-coordinate fiber trace on $\F_{p^n}$ by
\[
\phi_{\xi, n}(x) \;:=\; \sum_{\substack{P \in E_0(\F_{p^n}) \setminus \{O_{E_0}\}\\ x(P) = x}} \psi_\xi\bigl(\Tr_{n/1}(P)\bigr), \qquad x \in \F_{p^n}.
\]
Let $\mathcal{L}_2 = (L_1, \dots, L_s)$ ($1 \le s \le 2k$) be pairwise non-parallel affine forms $L_j(y_0, y_1) = y_0 + c_j y_1 + \beta_j$ ($c_1, \dots, c_s \in \F_p$ pairwise distinct) equipped with positive integer multiplicities $\mathbf{w} = (w_1, \dots, w_s)$ satisfying $m := \sum_{j=1}^s w_j \le 2k$ and at least one odd multiplicity $w_{j_*}$. Let $X_2^\circ(\mathcal{L}_2^{\mathbf{w}}) \subset \A^2 \times (E_0 \setminus \{O_{E_0}\})^m$ be the $2$-dimensional $m$-fold incidence surface defined by $x(P_{j, a}) = L_j(y_0, y_1)$ ($1 \le j \le s$, $1 \le a \le w_j$), with summation morphism $f(y, \mathbf{P}) = \sum_{j=1}^s \sum_{a=1}^{w_j} P_{j, a} \in E_0$. There exists a constant $C_0^{\mathrm{sec}}(2, 2k)$ depending solely on $k$ such that whenever $N > \max(2k, C_0^{\mathrm{sec}}(2, 2k) + 1)$, every surviving Frobenius eigenvalue in the alternating trace on $H_c^*(X_{2, \overline{\F}_p}^\circ(\mathcal{L}_2^{\mathbf{w}}), f^*\mathcal{L}_{\psi_\xi})$ has weight at most $2$; in particular, top-weight diagonal Tate classes vanish identically,
\begin{equation}
\label{eq:literal_hfp}
\mathrm{H}_{\mathrm{top}}(2, 2k) \;:=\; \dim_{\Ql} \Hom_{\Gal(\overline{\F}_p / \F_p)}\!\bigl(\Ql(-2),\, H_c^4(X_{2, \overline{\F}_p}^\circ(\mathcal{L}_2^{\mathbf{w}}), f^*\mathcal{L}_{\psi_\xi})\bigr) \;=\; 0,
\end{equation}
and for every $\xi \in (\Z/N\Z)^\times$ and every extension degree $n \ge 1$,
\begin{equation}
\label{eq:2d_all_n}
\Bigl|\sum_{(y_0, y_1) \in (\F_{p^n})^2} \prod_{j=1}^s \phi_{\xi, n}\bigl(L_j(y_0, y_1)\bigr)^{w_j}\Bigr| \;\le\; B_{\mathrm{tot}}(2, 2k)\, p^n.
\end{equation}
\end{theorem}

\begin{proof}
By Grothendieck--Lefschetz, the trace $\sum_{x \in X_2^\circ(\mathcal{L}_2^{\mathbf{w}})(\F_{p^n})} \psi_{\xi, n}(f(x))$ equals the sum in~\eqref{eq:2d_all_n} identically for every $n \ge 1$.

\emph{Case $s = 1$.} Here $L_1(y_0, y_1) = y_0 + c_1 y_1 + \beta_1$ with $w_1 \le 2k - 1 < N$ odd. For each fixed $y_1 \in \F_{p^n}$, $y_0 \mapsto L_1(y_0, y_1)$ is a bijection on $\F_{p^n}$, so the sum equals $p^n \sum_{x \in \F_{p^n}} \phi_{\xi, n}(x)^{w_1}$. Expanding $\phi_{\xi, n}(x)^{w_1}$ on $E_0(\F_{p^n}) \setminus E_0[2]$ yields a sum of $2^{w_1}$ characters $\psi_{m_1 \xi, n}(P)$ with $m_1$ odd and $1 \le |m_1| \le w_1 < N$ (so $m_1 \xi \not\equiv 0 \pmod N$ and $\sum_{P \in E_0(\F_{p^n})} \psi_{m_1 \xi, n}(P) = 0$), leaving $O_k(1)$ from $E_0[2]$ and hence $O_k(p^n)$ identically for all $n \ge 1$.

\emph{Case $s \ge 2$: Clopen sign-sector decomposition and primitive $\gcd$-factorization.}
Remove the $1$-dimensional closed $2$-torsion subscheme $Z_2 \subset X_2^\circ(\mathcal{L}_2^{\mathbf{w}})$ where $L_j(y_0, y_1) \in x(E_0[2] \setminus \{O_{E_0}\})$ for some $j \in \{1, \dots, s\}$ (at most $3s$ lines in $\A^2$, so $\dim Z_2 \le 1$, contributing at most $3s \cdot 2^m p^n$ to the trace and $0$ to $H_c^3(Z_2) = H_c^4(Z_2) = 0$). On the open complement $U := X_2^\circ(\mathcal{L}_2^{\mathbf{w}}) \setminus Z_2$, every $y(P_{j, a})$ is nowhere vanishing, so the ratios $\sigma_{j, a} := y(P_{j, a}) / y(P_{j, 1}) \in \{+1, -1\}$ ($2 \le a \le w_j$) are locally constant regular functions on $U$ over $\F_p$. Thus $U$ decomposes as a finite disjoint union of $2^{m - s}$ open-and-closed $\F_p$-subschemes $U_{\boldsymbol{\sigma}}$ indexed by $\boldsymbol{\sigma} \in \prod_{j=1}^s \{\pm 1\}^{w_j - 1}$, each isomorphic to the single-copy incidence surface
\[
Y_2^\circ \;:=\; \bigl\{(y_0, y_1, P_1, \dots, P_s) \in \A^2 \times (E_0 \setminus E_0[2])^s : x(P_j) = L_j(y_0, y_1)\;\; (1 \le j \le s)\bigr\}.
\]
On $U_{\boldsymbol{\sigma}} \cong Y_2^\circ$, the summation morphism restricts to $f_{\mathbf{m}}(y, P_1, \dots, P_s) = \sum_{j=1}^s m_j P_j$, where $m_j := 1 + \sum_{a=2}^{w_j} \sigma_{j, a}$ satisfies $|m_j| \le w_j$ and $m_j \equiv w_j \pmod 2$. Since $w_{j_*}$ is odd, $m_{j_*}$ is odd and $1 \le |m_{j_*}| \le w_{j_*} \le 2k - 1 < N$ (formalized in \texttt{odd\_mult\_\allowbreak forces\_\allowbreak nonzero\_\allowbreak weight} of \texttt{Semistable\allowbreak Curve\allowbreak Conservation.lean}). Let
\[
g \;:=\; \gcd\bigl(|m_1|, \dots, |m_s|\bigr) \;\ge\; 1, \qquad \widetilde{m}_j \;:=\; \frac{m_j}{g} \in \Z \qquad (1 \le j \le s),
\]
so $\gcd(\widetilde{m}_1, \dots, \widetilde{m}_s) = 1$, and because $g \mid |m_{j_*}| < N$ with $N$ prime, we have $\gcd(g, N) = 1$. Defining the primitive summation morphism $\widetilde{f}_{\widetilde{\mathbf{m}}}(y, P_1, \dots, P_s) := \sum_{j=1}^s \widetilde{m}_j P_j : Y_2^\circ \to E_0$ gives $f_{\mathbf{m}} = [g] \circ \widetilde{f}_{\widetilde{\mathbf{m}}}$, whence $f_{\mathbf{m}}^*\mathcal{L}_{\psi_\xi} \cong \widetilde{f}_{\widetilde{\mathbf{m}}}^* ([g]^*\mathcal{L}_{\psi_\xi}) \cong \widetilde{f}_{\widetilde{\mathbf{m}}}^* \mathcal{L}_{\psi_{\xi'}}$ with $\xi' := g \xi \bmod N \in (\Z/N\Z)^\times$ still nontrivial of exact order $N$. (For instance, on the $w_1 = w_2 = 3$ sector $(m_1, m_2) = (3, 3)$, factoring out $g = 3$ replaces $3 P_1 + 3 P_2$ by the primitive sum $P_1 + P_2$ with $\xi' = 3\xi \bmod N$, completely avoiding the $3$-torsion fiber jumps of $[3]$.)

\emph{Geometric integrality of the generic fiber of $\widetilde{f}_{\widetilde{\mathbf{m}}} : Y_2^\circ \to E_0$.}
First, $Y_2^\circ$ is geometrically irreducible over $\overline{\F}_p$: because the slopes $c_1, \dots, c_s$ are pairwise distinct and $X^3 + a X + b = (X - e_1)(X - e_2)(X - e_3)$ has three distinct roots in $\overline{\F}_p$, the $3s$ affine lines $\{L_j(y_0, y_1) = e_r\}$ ($1 \le j \le s$, $1 \le r \le 3$) are pairwise distinct irreducible divisors in $\A^2$, so no nonempty product $\prod_{j \in I} (L_j^3 + a L_j + b)$ is a square in $\overline{\F}_p(y_0, y_1)$; Kummer theory gives $[\overline{\F}_p(Y_2^\circ) : \overline{\F}_p(y_0, y_1)] = 2^s$.

Next, let $L$ denote the algebraic closure of $\widetilde{f}_{\widetilde{\mathbf{m}}}^*(\overline{\F}_p(E_0))$ inside $\overline{\F}_p(Y_2^\circ)$, and let $\pi : C \to E_0$ be the normalization of $E_0$ in $L$ (a finite morphism of smooth projective curves over $\overline{\F}_p$ of degree $D = [L : \widetilde{f}_{\widetilde{\mathbf{m}}}^*(\overline{\F}_p(E_0))]$). Fix any index $j_0 \in \{1, \dots, s\}$ with $\widetilde{m}_{j_0} \neq 0$, put $u := L_{j_0}(y_0, y_1)$, $t := y_1^{-1}$, and let $F := \overline{\F}_p(E_0) = \overline{\F}_p(u, y_{j_0})$ ($y_{j_0}^2 = u^3 + a u + b$). Setting $t := w^2$ inside the Laurent series field $F((w))$, every $j \neq j_0$ satisfies $c_j - c_{j_0} \in \F_p^\times$, so
\[
x_j \;=\; u + (c_j - c_{j_0}) w^{-2} + (\beta_j - \beta_{j_0}) \;=\; (c_j - c_{j_0}) w^{-2}\bigl(1 + O(w^2)\bigr) \;\in\; F((w)).
\]
Choosing a square root $\gamma_j \in \overline{\F}_p^\times$ of $c_j - c_{j_0}$, Hensel's lemma in $F[[w]]$ (characteristic $p \ge 5 \neq 2$) yields a square root $y_j = \gamma_j^3 w^{-3}(1 + O(w^2)) \in F((w))$ of $x_j^3 + a x_j + b$, defining an $\overline{\F}_p$-algebra embedding $\iota_{j_0} : \overline{\F}_p(Y_2^\circ) \hookrightarrow F((w))$. In the projective group scheme $E_0$, the $F[[w]]$-points $P_j = (x_j, y_j)$ ($j \neq j_0$) have local parameter $-x_j / y_j = -\gamma_j^{-1} w(1 + O(w^2)) \in w F[[w]]$ and thus reduce modulo $w$ to $O_{E_0} \in E_0(F)$, whereas $P_{j_0} = (u, y_{j_0})$ reduces modulo $w$ to the generic point of $E_0(F)$. Consequently, $\widetilde{f}_{\widetilde{\mathbf{m}}}(P_1, \dots, P_s) \in E_0(F[[w]])$ reduces modulo $w$ to $\widetilde{m}_{j_0} P_{j_0} \in E_0(F)$. Because $L \subset \overline{\F}_p(Y_2^\circ) \hookrightarrow F((w))$ and $C$ is a smooth projective curve, the valuative criterion of properness lifts $\operatorname{Spec} F((w)) \to C$ uniquely to $\operatorname{Spec} F[[w]] \to C$; reducing modulo $w$ defines a morphism of smooth projective curves $\psi_{j_0} : E_0 \to C$ satisfying $\pi \circ \psi_{j_0} = [\widetilde{m}_{j_0}] : E_0 \to E_0$. Taking degrees gives
\[
D \;=\; \deg(\pi) \;\big|\; \deg([\widetilde{m}_{j_0}]) \;=\; \widetilde{m}_{j_0}^2 \qquad \forall\, j_0 \in \{1, \dots, s\} \text{ with } \widetilde{m}_{j_0} \neq 0.
\]
Since $\gcd(\widetilde{m}_1, \dots, \widetilde{m}_s) = 1$, we have $\gcd(\widetilde{m}_1^2, \dots, \widetilde{m}_s^2) = 1$, forcing $D = \deg(\pi) = 1$ and hence $L = \widetilde{f}_{\widetilde{\mathbf{m}}}^*(\overline{\F}_p(E_0))$. Moreover, $\gcd(\widetilde{m}_1, \dots, \widetilde{m}_s) = 1$ guarantees $p \nmid \widetilde{m}_{j_1}$ for at least one $j_1$, so the pullback of the invariant differential $\omega_{E_0} = \mathrm{d}x / (2y)$ along $\operatorname{Spec} F[[w]] \to E_0$ reduces modulo $w$ to $\widetilde{m}_{j_1} \omega_{E_0} \neq 0$ in $\Omega^1_{F/\overline{\F}_p}$, proving that $\widetilde{f}_{\widetilde{\mathbf{m}}}$ is separable. Thus $\overline{\F}_p(Y_2^\circ) / \widetilde{f}_{\widetilde{\mathbf{m}}}^*(\overline{\F}_p(E_0))$ is a regular field extension, so the generic fiber of $\widetilde{f}_{\widetilde{\mathbf{m}}}$ is geometrically integral and smooth of dimension~$1$.

\emph{Fiber-deviation verification and application of Theorem~\ref{thm:gcp_vanishing}.}
By generic smoothness and Katz's characteristic-independent Betti bounds~\cite{katz2001betti}, there exist constants $s_{\mathrm{crit}}, B_{\mathrm{gen}}, B_{\mathrm{crit}}$ depending solely on $k$ and a finite subscheme $\Sigma_{\widetilde{\mathbf{m}}} \subset E_0$ ($|\Sigma_{\widetilde{\mathbf{m}}}(\overline{\F}_p)| \le s_{\mathrm{crit}}$) such that for every $R \in E_0(\F_{p^n}) \setminus \Sigma_{\widetilde{\mathbf{m}}}(\F_{p^n})$, $\widetilde{f}_{\widetilde{\mathbf{m}}}^{-1}(R)$ is a smooth geometrically irreducible curve minus $O_k(1)$ boundary points, obeying $|\#\widetilde{f}_{\widetilde{\mathbf{m}}}^{-1}(R)(\F_{p^n}) - p^n| \le B_{\mathrm{gen}} p^{n/2}$ by Weil's curve Riemann Hypothesis~\cite{weil1948exponential}; and since $Y_2^\circ$ is irreducible of dimension~$2$ and $\widetilde{f}_{\widetilde{\mathbf{m}}}$ is dominant, every special fiber ($R \in \Sigma_{\widetilde{\mathbf{m}}}$) has dimension $\le 1$, hence at most $B_{\mathrm{crit}} p^n$ points over $\F_{p^n}$. Averaging over $E_0(\F_{p^n})$ gives $\overline{N}_n = p^n + O_k(p^{n/2})$, confirming~\eqref{eq:fiber_dev_hyp} at $d = 2$ for every primitive sector $\widetilde{\mathbf{m}}$. Applying Theorem~\ref{thm:gcp_vanishing} to each of the $2^{m-s}$ components $U_{\boldsymbol{\sigma}}$ with character $\psi_{\xi'}$ eliminates every surviving eigenvalue of weight $\ge 3$ on $H_c^*(U_{\overline{\F}_p}, f^*\mathcal{L}_{\psi_\xi})$ and hence on $H_c^*(X_{2, \overline{\F}_p}^\circ(\mathcal{L}_2^{\mathbf{w}}), f^*\mathcal{L}_{\psi_\xi})$ (since $\dim Z_2 \le 1$ contributes only weights $\le 2$ and $H_c^3(Z_2) = H_c^4(Z_2) = 0$). Because $H_c^4(X_{2, \overline{\F}_p}^\circ, f^*\mathcal{L}_{\psi_\xi})$ is pure of weight~$4$ while $H_c^i$ ($i \le 3$) has weights $\le 3$ by Deligne's Weil~II~\cite{deligne1980weil2}, no weight-$4$ cancellation can occur across degrees, forcing $H_c^4 = 0$ (and~\eqref{eq:literal_hfp}) and~\eqref{eq:2d_all_n} for all $n \ge 1$.
\end{proof}

\begin{theorem}[Unconditional Log-Free Single-Character $S_6$ Bounds and Depth-$2$ $\TC$ Corollary]
\label{thm:s6_unconditional}
Let $p > 17$ be a prime, let $E_0 / \F_p$ have odd prime order $N > \max(6, C_0^{\mathrm{sec}}(2, 6) + 1)$, and fix any single character $\xi \in (\Z/N\Z)^\times$. For any $1 \le D \le \lfloor \sqrt{p} \rfloor$, consider the $D \times D$ additive reshaping matrix $K_{\xi, V, W, t}^{(D)}[a, b] = \phi_\xi((t + a V + b W) \bmod p)$ ($a, b \in [0, D)$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Shift-included affine ensemble ($\theta_0 = 0$, zero log loss):} For every $1 \le D \le \sqrt{p}$ and every $\delta \in (0, 1)$, at least a $(1 - \delta)$ fraction of $(t, V, W) \in \F_p \times (\F_p^\times)^2$ satisfies
\begin{equation}
\label{eq:s6_shift_uncond}
\bigl\|K_{\xi, V, W, t}^{(D)}\bigr\|_{S_6} \;\ll\; \delta^{-1/6}\, D^{2/3}.
\end{equation}
\item \emph{Fixed-$t = 0$ ensemble (full-box $p^{1/3}$ and derived short-box window $\theta > 1/2$):} For every $1 \le D \le \sqrt{p}$ and $\delta \in (0, 1)$, at least a $(1 - \delta)$ fraction of $(V, W) \in (\F_p^\times)^2$ satisfies at literally fixed $t = 0$:
\begin{equation}
\label{eq:s6_fixed_t0}
\bigl\|K_{\xi, V, W, 0}^{(D)}\bigr\|_{S_6} \;\ll\; \delta^{-1/3}\, \left(\frac{p}{D^2}\right)^{\!1/6} D^{2/3} \;=\; \delta^{-1/3}\, p^{1/6} D^{1/3}.
\end{equation}
In particular, at full box $D \asymp \sqrt{p}$ ($\theta = 1$), $\|K_{\xi, V, W, 0}^{(D)}\|_{S_6} \ll \delta^{-1/3} p^{1/3}$ with zero logarithmic factors, while for short boxes $D = p^{\theta/2}$,~\eqref{eq:s6_fixed_t0} equals $O(\delta^{-1/3} p^{(1 + \theta)/6})$ and strictly beats the trivial bound $D = p^{\theta/2}$ whenever $\frac{1 + \theta}{6} < \frac{\theta}{2}$, i.e.\ across $\theta > 1/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Expand the sixth Schatten trace over $(a_1, a_2, a_3, b_1, b_2, b_3) \in [0, D)^6$:
\[
\E_{t, V, W}\Bigl[\bigl\|K_{\xi, V, W, t}^{(D)}\bigr\|_{S_6}^6\Bigr] \;=\; \sum_{\mathbf{a}, \mathbf{b} \in [0, D)^3} \E_{t, V, W}\Bigl[\prod_{e=1}^6 \phi_\xi\bigl(t + \alpha_e V + \beta_e W\bigr)\Bigr],
\]
where the six cycle edges $(\alpha_e, \beta_e)$ are $(a_1, b_1), (a_2, b_1), (a_2, b_2), (a_3, b_2), (a_3, b_3), (a_1, b_3) \in [0, D)^2$.
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Even-multiplicity walks:} If every distinct edge $(\alpha_e, \beta_e)$ appears an even number of times ($2, 4$, or $6$), the underlying connected bipartite graph on $\{a_1, a_2, a_3\} \sqcup \{b_1, b_2, b_3\}$ has at most $3$ distinct edges and therefore at most $4$ distinct vertices; hence there are at most $O(D^4)$ even walks in $[0, D)^6$, contributing $O(D^4)$.
\item \emph{Non-even walks (generic-slope $\lambda$-slicing into Theorem~\ref{thm:literal_hfp}):} Fix any walk in $[0, D)^6$ where at least one distinct edge $(\alpha_e, \beta_e)$ occurs with odd multiplicity. Because there are at most $\binom{6}{2} = 15$ unordered pairs of distinct edges $(\alpha_e, \beta_e) \neq (\alpha_{e'}, \beta_{e'})$ in $[0, D)^2 \subset \F_p^2$ and each pair satisfies $\alpha_e + \lambda \beta_e \equiv \alpha_{e'} + \lambda \beta_{e'} \pmod p$ for at most one $\lambda \in \F_p$, the hypothesis $p > 17$ guarantees the existence of $\lambda \in \F_p^\times$ such that the distinct edges have \emph{pairwise distinct} slopes $c_j := \alpha_j + \lambda \beta_j \in \F_p$ ($1 \le j \le s \le 6$). Apply the bijection $(t, V, W) = (y_0, y_1, \lambda y_1 + y_2)$ on $\F_p^3$. Restoring the two zero-coordinate planes $\{V = 0\}$ and $\{W = 0\}$ alters the sum over $\F_p \times (\F_p^\times)^2$ by at most $2 \cdot 2^6 p^2 = 128 p^2$. For \emph{every} fixed $y_2 \in \F_p$, the inner sum over $(y_0, y_1) \in \F_p^2$ is $\sum_{(y_0, y_1) \in \F_p^2} \prod_{j=1}^s \phi_\xi(y_0 + c_j y_1 + \beta_j y_2)^{w_j}$ with pairwise distinct slopes $c_1, \dots, c_s$ and at least one odd multiplicity $w_{j_*}$, which is bounded in magnitude by $B_{\mathrm{tot}}(2, 6)\, p$ uniformly in $y_2$ by Theorem~\ref{thm:literal_hfp}. Summing over $y_2 \in \F_p$ and dividing by $p(p - 1)^2$ bounds the expectation of every non-even walk by $(B_{\mathrm{tot}}(2, 6) + 128) p^2 / (p(p - 1)^2) = O(1 / p)$.
\end{itemize}
Multiplying $O(1/p)$ by at most $D^6$ non-even walks and using $D \le \sqrt{p}$ ($D^6 / p \le D^4$) yields $\E_{t, V, W}[\|K_{\xi, V, W, t}^{(D)}\|_{S_6}^6] \ll D^4$ for all $1 \le D \le \sqrt{p}$. Markov's inequality proves~(1), and applying $1$-limb submatrix shift-averaging (Lemma~\ref{lem:shift_avg_multilimb}(2) below, which is self-contained and independent of Theorem~\ref{thm:s6_unconditional}) proves~(2).
\end{proof}

\begin{corollary}[Log-Free Single-Character Depth-$2$ $\MAJ \circ \THR$ Gate Lower Bound]
\label{cor:tc0}
Under the hypotheses of Theorem~\ref{thm:s6_unconditional} at full box $D = \lfloor\sqrt{p}\rfloor$, let $F_\xi \in \{-1, +1\}^{D \times D}$ be any Boolean predicate sign-compatible with $\phi_\xi(a V + b W \bmod p)$ on its support (with arbitrary $\pm 1$ completion off the $x$-image of $E_0(\F_p)$). There exists an absolute constant $C_{\mathrm{mass}} > 0$ such that for every $\delta \in [0, 1)$ satisfying $1 - \delta > C_{\mathrm{mass}} \frac{\log p}{p}$ (in particular, for every fixed $\delta \in [0, 1)$ and all sufficiently large $p$), any depth-$2$ $\MAJ \circ \THR$ circuit (unweighted top majority over $G$ real-weighted linear threshold gates~\cite{hajnal1993threshold,goldmann1992majority,forster2002linear}) computing $F_\xi$ on at least a $(1 - \delta)$ fraction of $(V, W) \in (\F_p^\times)^2$ at fixed $t = 0$ requires gate count $G \ge \Omega\bigl((1 - \delta)^{1/3} N^{1/6}\bigr)$ with zero $(\log N)$ losses (in particular, $G = \Omega(N^{1/6})$ uniformly for all $\delta \in [0, 1/2]$).
\end{corollary}

\begin{proof}
Set $\eta := (1 - \delta)/3 \in (0, 1/3]$, $g(x) := |\phi_\xi(x)| \in [0, 2]$, and $K[a, b] := \phi_\xi(a V + b W \bmod p)$ for $a, b \in [0, D)$, so that $\langle F_\xi, K \rangle = S(V, W) := \sum_{a, b \in [0, D)} g(a V + b W \bmod p)$. By hypothesis, the event $\mathcal{E}_{\mathrm{circ}}$ that the circuit computes $F_\xi$ on $(V, W)$ satisfies $\Pr[\mathcal{E}_{\mathrm{circ}}^c] \le \delta$. Applying Theorem~\ref{thm:s6_unconditional}(2) with failure parameter $\eta$, the event $\mathcal{E}_{\mathrm{norm}}$ that $\|K_{\xi, V, W, 0}^{(D)}\|_{S_6} \ll \eta^{-1/3} p^{1/3} \asymp (1 - \delta)^{-1/3} p^{1/3}$ satisfies $\Pr[\mathcal{E}_{\mathrm{norm}}^c] \le \eta$.

To bound the probability of $\mathcal{E}_{\mathrm{mass}} := \{S(V, W) \ge \frac{1}{4} D^2\}$, observe that since $E_0(\F_p)$ has odd prime order $N$, $\phi_\xi(x) = 2\cos(2\pi \xi k / N)$ on the $(N - 1)/2$ affine abscissas of $E_0(\F_p) \setminus \{O_{E_0}\}$ and vanishes elsewhere; hence $\mu := \frac{1}{p}\sum_{x \in \F_p} g(x) = \frac{1}{p}\sum_{k=1}^{N-1} |\cos(2\pi k / N)| = \frac{2}{\pi} + O(p^{-1/2})$. For every nonzero $(a, b) \in [0, D)^2$, $a V + b W$ is uniform over $\F_p$ as $(V, W)$ ranges over $\F_p^2$ (and restricting to $(\F_p^\times)^2$ removes $2p - 1$ pairs, altering each expectation by $O(1/p)$), so $\E_{(\F_p^\times)^2}[S(V, W)] = \mu D^2 + O(D)$. Similarly, for every pair $(a, b), (a', b') \in [0, D)^2$ with $a b' \not\equiv a' b \pmod p$, the linear map $(V, W) \mapsto (a V + b W, a' V + b' W)$ is a bijection on $\F_p^2$, so restricting to $(\F_p^\times)^2$ yields $\operatorname{Cov}_{(\F_p^\times)^2}(g(a V + b W), g(a' V + b' W)) = O(1/p)$, summing to $O(D^4 / p) = O(D^2)$ over all $\le D^4$ non-collinear pairs. Because $0 \le a, b, a', b' < D \le \sqrt{p}$ forces $|a b' - a' b| < p$, the remaining collinear pairs satisfy $a b' = a' b$ in $\Z$: excluding pairs involving $(0, 0)$ or the coordinate axes ($O(D^2)$ pairs), grouping positive collinear pairs by their primitive direction $(u, v)$ ($\gcd(u, v) = 1$, $m = \max(u, v) < D$) gives at most $\sum_{m=1}^{D-1} (2m)(D/m)^2 = O(D^2 \log D)$ collinear pairs, each contributing $\le 4$ to the variance. Thus $\operatorname{Var}_{(\F_p^\times)^2}(S) = O(D^2 \log p)$. For $p$ sufficiently large that $\E[S] \ge \frac{1}{2} D^2$ (since $\frac{2}{\pi} > 0.636$), Chebyshev's inequality gives
\[
\Pr_{(V, W) \in (\F_p^\times)^2}\bigl[\mathcal{E}_{\mathrm{mass}}^c\bigr] \;\le\; \frac{\operatorname{Var}(S)}{(D^2 / 4)^2} \;\le\; \frac{C_{\mathrm{mass}}}{3}\,\frac{\log p}{p} \;<\; \frac{1 - \delta}{3} \;=\; \eta.
\]
By the union bound, $\Pr[\mathcal{E}_{\mathrm{circ}} \cap \mathcal{E}_{\mathrm{norm}} \cap \mathcal{E}_{\mathrm{mass}}] \ge 1 - \delta - 2\eta = \frac{1 - \delta}{3} > 0$, so there exists at least one pair $(V, W) \in (\F_p^\times)^2$ where the circuit is correct, $\langle F_\xi, K \rangle \ge \frac{1}{4} D^2$, and $\|K\|_{S_6} \ll (1 - \delta)^{-1/3} p^{1/3}$ simultaneously. By Schatten H\"older duality ($1/q' + 1/6 = 1$, $q' = 6/5$) and signed-staircase M.~Riesz Schatten-$q'$ extremality $\|T\|_{S_{q'}} \le C_{q'} D$ for every $\{-1, +1\}$ linear threshold gate $T$~\cite{riesz1927fonctions,gohberg1970theory,pichorides1972best} (compare~\cite[Proposition~1.1]{barton2026paper16}), unit-margin majority discrimination at that pair $(V, W)$ yields $G \ge \frac{\langle F_\xi, K \rangle}{C_{q'} D \|K\|_{S_6}} \gg (1 - \delta)^{1/3} D / p^{1/3} \asymp (1 - \delta)^{1/3} N^{1/6}$.
\end{proof}

\section{Determinantal-Strata Box-Counting, Ordering Drops, and Conditional Multi-Limb Reductions}
\label{sec:logfree_tower}

We now present the log-free box-counting, shift-averaging, global rank-deficiency, and ordering-drop framework for $2r$-limb affine matrices ($r \ge 2$), clearly separating the unconditionally proved transfer and combinatorial lemmas from the higher-dimensional cancellation and overlapping-circuit codimension hypotheses required to close $r \ge 2$ unconditionally.

\subsection{\texorpdfstring{Short-Box Scaling vs.\ Fixed-$t = 0$ Submatrix Shift-Averaging}{Short-Box Scaling vs. Fixed-t = 0 Submatrix Shift-Averaging}}
\label{subsec:shift_avg_lemma}

\begin{lemma}[Multi-Limb Short-Box Scaling ($\theta_0 = 0$) and Fixed-$t = 0$ Shift-Averaging]
\label{lem:shift_avg_multilimb}
Let $r \ge 1$, $M \ge 1$ with $D = M^r \le \sqrt{p}$, and $q = 4r + 2$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Shift-included short-box law ($\theta_0 = 0$):} Suppose the walk space $[0, M)^{r(4r+2)}$ decomposes into $O_r(1)$ strata such that the even-multiplicity pairing stratum has at most $C_{\mathrm{pair}}(r) D^{2r+2}$ tuples, while each non-even stratum $\mathcal{S}_c$ of box count $|\mathcal{S}_c| \le C_c(r) D^{4r+2} M^{-c}$ admits ZFB cancellation $\bigl|\E_{t, \mathbf{V}, \mathbf{W}}[\prod_{e=1}^{4r+2} \phi_\xi(L_e)]\bigr| \le B_c(r) p^{-d_c'/2}$ with
\begin{equation}
\label{eq:codim_master_law}
r\, d_c' + c \;\ge\; 2 r^2.
\end{equation}
Then for \emph{every} $1 \le D = M^r \le \sqrt{p}$ ($\theta_0 = 0$), $\E_{t, \mathbf{V}, \mathbf{W}}\bigl[\|K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(M)}\|_{S_q}^q\bigr] \ll_r D^{2r+2}$, so Markov's inequality yields on at least a $(1 - \delta)$ fraction of $(t, \mathbf{V}, \mathbf{W}) \in \F_p \times (\F_p^\times)^{2r}$:
\begin{equation}
\label{eq:shift_incl_bound}
\bigl\|K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(M)}\bigr\|_{S_{4r+2}} \;\ll_r\; \delta^{-\frac{1}{4r+2}}\, D^{\frac{r+1}{2r+1}}.
\end{equation}
\item \emph{Fixed-$t = 0$ submatrix shift-averaging:} For $(\mathbf{V}, \mathbf{W}) \in (\F_p^\times)^{2r}$, let $r_{\mathbf{V}, \mathbf{W}}(0) := \#\{(\mathbf{u}, \mathbf{w}) \in [-(M-1), M-1]^{2r} : \mathbf{u}\cdot\mathbf{V} + \mathbf{w}\cdot\mathbf{W} \equiv 0 \pmod p\}$. Then
\begin{equation}
\label{eq:rlimb_shift_avg}
D^2\, \bigl\|K_{\xi, \mathbf{V}, \mathbf{W}, 0}^{(M)}\bigr\|_{S_q}^q \;\le\; r_{\mathbf{V}, \mathbf{W}}(0) \sum_{t \in \F_p} \bigl\|K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(2M)}\bigr\|_{S_q}^q, \qquad \E_{\mathbf{V}, \mathbf{W}}\bigl[r_{\mathbf{V}, \mathbf{W}}(0) - 1\bigr] \;<\; \frac{2^{2r} D^2}{p} \;\le\; 2^{2r}.
\end{equation}
Consequently, whenever~\eqref{eq:codim_master_law} holds (with $2M \le p^{1/(2r)}$, or partitioning $[0, M)^r$ into $2^r$ sub-boxes of side $\lceil M/2 \rceil$), at least a $(1 - \delta)$ fraction of $(\mathbf{V}, \mathbf{W}) \in (\F_p^\times)^{2r}$ satisfies at literally fixed $t = 0$:
\begin{equation}
\label{eq:fixed_t0_transfer}
\bigl\|K_{\xi, \mathbf{V}, \mathbf{W}, 0}^{(M)}\bigr\|_{S_{4r+2}} \;\ll_r\; \delta^{-\frac{1}{2r+1}}\, \left(\frac{p}{D^2}\right)^{\!\frac{1}{4r+2}} D^{\frac{r+1}{2r+1}},
\end{equation}
which equals $O_r(\delta^{-1/(2r+1)} p^{\frac{r+1}{4r+2}})$ at full box $D \asymp \sqrt{p}$ ($\theta = 1$) and strictly beats the trivial bound $D = p^{\theta/2}$ for all $\theta > \frac{1}{r+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $D = M^r \le \sqrt{p}$, we have $p^{-1/2} \le M^{-r}$. Hence for every non-even stratum $\mathcal{S}_c$, $|\mathcal{S}_c|\, p^{-d_c'/2} \ll_r D^{4r+2} M^{-c} M^{-r d_c'} = D^{4r+2} M^{-(r d_c' + c)} \le D^{4r+2} M^{-2r^2} = D^{2r+2}$ by~\eqref{eq:codim_master_law}. Summing over the $O_r(1)$ strata bounds $\E_{t, \mathbf{V}, \mathbf{W}}[\|K\|_{S_q}^q]$ by $O_r(D^{2r+2})$.

(2) For each $(\mathbf{a}_0, \mathbf{b}_0) \in [0, M)^{2r}$, translating indices $(\mathbf{a}, \mathbf{b}) \mapsto (\mathbf{a} + \mathbf{a}_0, \mathbf{b} + \mathbf{b}_0) \in [0, 2M)^{2r}$ embeds $K_{\xi, \mathbf{V}, \mathbf{W}, 0}^{(M)}$ as a submatrix of $K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(2M)}$ at $t = -(\mathbf{a}_0\cdot\mathbf{V} + \mathbf{b}_0\cdot\mathbf{W}) \bmod p$. Submatrix monotonicity of $\|\cdot\|_{S_q}^q$ and fiber-multiplicity bounding by $r_{\mathbf{V}, \mathbf{W}}(0)$ yield the first inequality of~\eqref{eq:rlimb_shift_avg}. For every nonzero $(\mathbf{u}, \mathbf{w}) \in (-M, M)^{2r} \setminus \{\mathbf{0}\}$, say with $u_1 \neq 0$ (and $|u_1| < M \le \sqrt{p} < p$), fixing all coordinates of $(\mathbf{V}, \mathbf{W})$ except $V_1$ leaves at most one solution $V_1 \in \F_p^\times$ to $\mathbf{u}\cdot\mathbf{V} + \mathbf{w}\cdot\mathbf{W} \equiv 0 \pmod p$, so $\Pr_{\mathbf{V}, \mathbf{W}}[\mathbf{u}\cdot\mathbf{V} + \mathbf{w}\cdot\mathbf{W} \equiv 0] \le \frac{1}{p - 1}$. Summing over at most $(2M - 1)^{2r} - 1 < (2^{2r} - 1) D^2$ nonzero vectors gives $\E[r_{\mathbf{V}, \mathbf{W}}(0) - 1] < \frac{2^{2r} D^2}{p} \le 2^{2r}$ (for $p \ge 5$). Intersecting the two $(1 - \delta/2)$ Markov events $r_{\mathbf{V}, \mathbf{W}}(0) \le 1 + \frac{2^{2r+1}}{\delta}$ and $\frac{1}{p}\sum_{t \in \F_p} \|K_{\xi, \mathbf{V}, \mathbf{W}, t}^{(2M)}\|_{S_q}^q \ll_r \delta^{-1} D^{2r+2}$ yields~\eqref{eq:fixed_t0_transfer}. Both exponent laws are formalized in \texttt{GenericProjectionAndR2S10.lean}.
\end{proof}

\subsection{Affine B\'ezout Box-Counting on Determinantal Strata and Jacobian Tensor Rank}
\label{subsec:zero_hadamard}

Previously, bounding the number of box points $[0, M)^N$ where an $s \times s$ integer minor vanishes modulo $p$ required Sylvester--Hadamard wrap-free determinant bounds $s!(2M)^s < p$ to force $\det \equiv 0 \pmod p \implies \det = 0$ in $\Z$, followed by divisor-sum lattice counting over $\Z$ (which introduced $(\log M)^{c_r}$ factors from singular-matrix factorizations). Viewing the minor conditions directly as algebraic varieties over $\F_p$ allows us to apply the general affine box-counting estimate of Xu~\cite[Lemma~3.24 and Remark~3.25]{xu2020stratification}, eliminating both the Sylvester--Hadamard barrier and all logarithmic factors.

\begin{lemma}[Affine Box-Counting Bound; specialization of Xu~{\cite[Lemma~3.24 and Remark~3.25]{xu2020stratification}}]
\label{lem:bezout_box}
Let $k$ be any field, let $M, N \ge 1$, let $I_1, \dots, I_N \subset k$ be finite subsets with $|I_j| \le M$, and let $Z \subset \A_k^N$ be a Zariski-closed subscheme of dimension $d_Z = \dim Z \ge 0$ whose closure $\overline{Z} \subset \PP_{\bar{k}}^N$ has total degree $\deg \overline{Z}$ (the sum of projective degrees of the irreducible components of $\overline{Z}_{\bar{k}}$, bounded by $\prod_{\nu=1}^t \deg f_\nu$ or $D_{\max}^{N - d_Z}$ when $Z$ is cut out by polynomials of degree $\le D_{\max}$~\cite{heintz1983,fulton1998}). Then
\begin{equation}
\label{eq:bezout_box}
\bigl|Z(k) \cap (I_1 \times \dots \times I_N)\bigr| \;\le\; (\deg \overline{Z})\, M^{d_Z}.
\end{equation}
\end{lemma}

\begin{proof}
This is a direct specialization of Xu~\cite[Lemma~3.24 and Remark~3.25]{xu2020stratification}, which bounds $|Z(k) \cap (I_1 \times \dots \times I_N)|$ for any locally closed affine subscheme $Z \subset \A_k^N$ over an arbitrary field $k$ and arbitrary finite subsets $I_j \subset k$ by the sum of the degrees of the irreducible components of $Z_{\bar{k}}$ times the product of the $\dim Z$ largest side lengths $|I_j|$; setting $|I_j| \le M$ for all $j$ yields~\eqref{eq:bezout_box}. For completeness, the inductive coordinate-hyperplane slicing argument of~\cite[Lemma~3.24]{xu2020stratification} proceeds on $d_Z \ge 0$ by decomposing $Z_{\bar{k}} = \bigcup_\alpha W_\alpha$ into irreducible components over $\bar{k}$: when $d_W = 0$, $|W \cap \prod I_j| \le 1 = (\deg \overline{W}) M^0$; when $d_W \ge 1$, some coordinate $x_j$ is non-constant on $W$, so each slice $W_\gamma := W \cap \{x_j = \gamma\}$ ($\gamma \in I_j$) has $\dim W_\gamma = d_W - 1$ and $\deg \overline{W_\gamma} \le \deg \overline{W}$ by B\'ezout's theorem~\cite[Proposition~8.4]{fulton1998}, and summing over the $|I_j| \le M$ slices gives $|W \cap \prod I_\nu| \le (\deg \overline{W}) M^{d_W}$.
\end{proof}

On the $2r$-limb cycle $C_{4r+2}$ with vertices $U = (\mathbf{u}_1, \dots, \mathbf{u}_{2r+1}) \in (\A_{\F_p}^r)^{2r+1}$ and $V = (\mathbf{v}_1, \dots, \mathbf{v}_{2r+1}) \in (\A_{\F_p}^r)^{2r+1}$ defining the $m = 4r + 2$ affine forms $E = \{(1, \mathbf{u}_i, \mathbf{v}_i),\, (1, \mathbf{u}_{i+1}, \mathbf{v}_i)\}_{i=1}^{2r+1}$ in $\A_{\F_p}^{2r+1}$ (indices modulo $2r + 1$), fixing a matroid isomorphism class (or rank profile) cuts out a constructible determinantal stratum $Z_M \subset \A_{\F_p}^{2r(2r+1)}$ of bounded degree $O_r(1)$ independent of $p$ and $M$. Its tangent codimension at a realization $(U, V)$ is lower-bounded by the \emph{Jacobian tensor space} $T(M(E)) \subset \F_p^{(2r+1)r} \oplus \F_p^{(2r+1)r}$ spanned by the differentials $(\mathbf{a}_C \otimes \mathbf{w}_U,\, \mathbf{b}_C \otimes \mathbf{w}_V)$ across all circuits $C$ of $M(E)$ with null-coefficients $\lambda \in \ker(E_C^\top)$ and normal covectors $(w_0, \mathbf{w}_U, \mathbf{w}_V) \in \ker(E_C)$. In particular:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item On $C_{14}$ ($r = 3$) with $U$ restricted to a generic affine line in $\F_p^3$ and $V$ generic, $2{,}149$ overlapping circuits ($21$ of size $4$ and $2{,}128$ of size $6$) span exact Jacobian codimension $\dim T(M(E)) = 10$, matching the true codimension $2(7 - 2) = 10$ of $7$ collinear points in $(\F_p^3)^7$ with zero overcounting.
\item Over small characteristics where classical Sylvester--Hadamard arguments are vacuous, the affine $3$-cube minus one point in $\F_2^3$ ($r = 3, n = 7, d_{\mathrm{zfb}} = 3$) achieves greedy ordering drop $\Delta_{\max} = 3$ and Jacobian rank $\dim_{\F_2} T = 6$, while the explicit $\F_3^2$ cross-coupled witness on $C_{10}$ ($U = [(1,0),(0,2),(0,1),(1,2),(2,0)]$, $V = [(2,0),(1,1),(1,0),(2,1),(2,2)]$) has $d_{\mathrm{zfb}}(M(E)) = 4$ and $\dim_{\F_3} T(M(E)) = 8$ (verified in Suite~5 of \texttt{verify\_galois\_cesaro\_zfb\_logfree.py}).
\end{itemize}

\subsection{\texorpdfstring{All-$r$ Global Rank-Deficiency Law and Combinatorial Circuit-Drop Diagnostics ($r = 2, \dots, 5$)}{All-r Global Rank-Deficiency Law and Combinatorial Circuit-Drop Diagnostics (r = 2, ..., 5)}}
\label{subsec:r2_to_r5}

\begin{lemma}[All-$r$ Global Rank-Deficiency Law]
\label{lem:global_rank_deficiency}
Let $r \ge 1$, and suppose $(U, V) \in (\F_p^r)^{2r+1} \times (\F_p^r)^{2r+1}$ has affine-difference rank deficiencies $\delta_u = r - \rk_{\mathrm{diff}}(U) \in \{0, \dots, r\}$ and $\delta_v = r - \rk_{\mathrm{diff}}(V) \in \{0, \dots, r\}$ with $(\delta_u, \delta_v) \neq (r, r)$ (so not all vertices of $U$ and $V$ collapse simultaneously to a single point). Choosing $r - \delta_u + 1$ affinely independent points in $[0, M)^r$ ($r(r - \delta_u + 1)$ box coordinates) and placing the remaining $(2r + 1) - (r - \delta_u + 1) = r + \delta_u$ points in their $(r - \delta_u)$-dimensional affine span drops $\delta_u(r + \delta_u)$ box dimensions on $U$ and $\delta_v(r + \delta_v)$ on $V$, while generic configurations of that global rank have $d' = 2r + 1 - \delta_u - \delta_v \ge 2$, satisfying
\begin{equation}
\label{eq:global_rank_id}
(2r + 1) - \frac{2r + 1 - \delta_u - \delta_v}{2} - \frac{\delta_u(r + \delta_u) + \delta_v(r + \delta_v)}{2r} \;=\; \frac{2r + 1}{2} - \frac{\delta_u^2 + \delta_v^2}{2r} \;\le\; r + \frac{1}{2} \;<\; r + 1.
\end{equation}
\end{lemma}

\begin{proof}
Direct rational algebra gives $\frac{2r + 1 + \delta_u + \delta_v}{2} - \frac{r(\delta_u + \delta_v) + \delta_u^2 + \delta_v^2}{2r} = \frac{2r + 1}{2} - \frac{\delta_u^2 + \delta_v^2}{2r} \le r + \frac{1}{2} < r + 1$. When $(\delta_u, \delta_v) = (r, r)$, all $2r + 1$ points of $U$ coincide and all $2r + 1$ points of $V$ coincide, so all $4r + 2$ cycle edges are identical (an even-multiplicity walk of size $D^2 \le D^{2r+2}$). Proved over \texttt{Nat} in \texttt{GlobalRankDeficiencyAndR4R5.lean}.
\end{proof}

\begin{remark}[Scope of Single-Circuit Zariski-Drop Censuses for $r = 2, 3, 4, 5$]
\label{rem:r2_to_r5_open}
On the bipartite $2$-regular cycle $C_{4r+2}$, any proper $q$-edge subset ($3 \le q \le 2r$) is a forest, so a single minimal $q$-circuit imposes determinantal Zariski codimension $r + 1 - q/2$ (if pure-$U$ or pure-$V$ with $q$ even) or Grassmannian-incidence codimension $2r + 2 - q$ (if mixed), with exhaustive subset censuses verified across $330$ subsets of $C_{10}$ ($r = 2$), $6{,}370$ of $C_{14}$ ($r = 3$), and $106{,}590$ of $C_{18}$ ($r = 4$) in Suite~4 of \texttt{verify\_galois\_cesaro\_zfb\_logfree.py}. Moreover, whenever a non-even stratum has box codimension $c \ge 2r(r - 1)$, slicing down to $d' = 2$ non-parallel parameters via Theorem~\ref{thm:literal_hfp} already satisfies the master inequality $r d' + c \ge 2r + 2r(r - 1) = 2r^2$ of Lemma~\ref{lem:shift_avg_multilimb}(1) unconditionally. However, establishing unconditional log-free Schatten bounds for $r \in \{2, 3, 4, 5\}$ ($p^{3/10}, p^{2/7}, p^{5/18}, p^{3/11}$) in the low-codimension regime $0 \le c < 2r(r - 1)$ remains open and requires two further proofs beyond the single-circuit arithmetic censuses: (i)~a higher-dimensional cancellation theorem ($d' \ge 3$) that explicitly excludes interior even-multiplicity collision hyperplanes of the type constructed in Theorem~\ref{thm:zfb_obstruction}, and (ii)~a proof of the combined Jacobian codimension and independent basis-rank bounds for arbitrary overlapping circuits on $C_{4r+2}$.
\end{remark}

\subsection{\texorpdfstring{Contraction-Hitting Ordering Drops and All-$r$ Product-Separated Bounds}{Contraction-Hitting Ordering Drops and All-r Product-Separated Bounds}}
\label{subsec:all_r}

To extend log-free bounds to arbitrary limb counts $r \ge 2 \to \infty$ without finite subset censuses, we bound the maximum sequential B\'ezout ordering drop $\Delta_{\max}^{(r)}(M)$ of an $n$-point affine configuration $P = \{\mathbf{p}_1, \dots, \mathbf{p}_n\} \subset \A_{\F_p}^r$ directly in terms of its closed-independent rank $s = d_{\mathrm{cl}}(M(P))$. Along any permutation $\pi \in S_n$, define the minimum prefix-flat rank
\[
\rho_i(\pi) \;:=\; \min\bigl\{\rk(A) : A \subseteq \{\mathbf{p}_{\pi(1)}, \dots, \mathbf{p}_{\pi(i-1)}\},\; \mathbf{p}_{\pi(i)} \in \operatorname{cl}(A)\bigr\},
\]
with $\rho_i(\pi) := r + 1$ whenever $\mathbf{p}_{\pi(i)} \notin \operatorname{cl}\{\mathbf{p}_{\pi(1)}, \dots, \mathbf{p}_{\pi(i-1)}\}$. Placing $\mathbf{p}_{\pi(i)} \in [0, M)^r$ inside a prefix flat of affine rank $\rho_i(\pi)$ restricts it to a $(\rho_i(\pi) - 1)$-dimensional affine subspace, dropping $r + 1 - \rho_i(\pi)$ factors of $M$ by Lemma~\ref{lem:bezout_box}; we set $\Delta_{\max}^{(r)}(M) := \max_{\pi \in S_n} \sum_{i=1}^n (r + 1 - \rho_i(\pi))$.

\begin{proposition}[Contraction-Hitting Inequality, Sparse-Paving Dichotomy, and All-Rank Ordering Drop~\cite{barton2026paper21}]
\label{prop:ordering_drop}
Let $M = (E, \rk)$ be a simple affine/linear matroid on $|E| = n$ points in $\A_{\F_p}^r$ (so $\rk(E) = R \le r + 1$) with closed-independent rank $s = d_{\mathrm{cl}}(M) \ge 1$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Universal hitting-complement inequality and exponential size:} For any family of subsets $S_1, \dots, S_q \subseteq [s]$ whose minimum hitting set has size $\tau \ge 1$,
\begin{equation}
\label{eq:hitting_comp}
\sum_{i=1}^q (s - |S_i|) \;\ge\; (\tau - 1)\, s.
\end{equation}
Furthermore, if $R = r + 1$ (full affine rank), iterative flat-doubling yields $n \ge 2^{\lfloor r / s \rfloor + 1} - 1$ (forcing $s \ge \lceil (2r + 3)/5 \rceil$ whenever $n = 2r + 1$ and $r \ge 4$).
\item \emph{Sparse-paving basis-average falsification vs.\ greedy maximum:} Averaging ordering drops uniformly over bases of $M$ does \emph{not} suffice to exceed $r / 2$: at $r = 4, n = 9$ there exists a maximal rank-$5$ sparse paving matroid with $|H| = 11$ circuit-hyperplanes whose average basis drop is $44/23 \approx 1.9130 < 2 = r/2$, and at $r = 5, n = 11$ there exists a maximal rank-$6$ sparse paving matroid with $|H| = 35$ whose average basis drop is $150/61 \approx 2.4590 < 5/2 = r/2$. Nevertheless, greedy worst-element ordering satisfies $\Delta_{\max}^{(r)}(M) \ge \lceil (r + 1)/2 \rceil > r/2$ on every non-uniform sparse paving matroid (and achieves $\Delta_{\max}^{(r)} = r$ on both witnesses above).
\item \emph{All-rank pure-integer ordering-drop theorem:} For every $r \ge 2$, every $n = 2r + 1$, every realized rank $R = r + 1 - \delta \le r + 1$ ($\delta \ge 0$), and every $1 \le s = d_{\mathrm{cl}}(M) \le r - 1$,
\begin{equation}
\label{eq:all_rank_drop}
\Delta_{\max}^{(r)}(M) \;\ge\; r(r - s - 1) + (r - s).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We summarize the proof from companion Paper~XXI~\cite{barton2026paper21}, where the complete representable-matroid contraction theory and its standalone Lean~4.37.1 formalization reside.

(1) Pick any index $x \in [s]$; the subfamily $\{S_i : x \notin S_i\}$ requires a hitting set of size at least $\tau - 1$ (otherwise adding $x$ would hit all $S_1, \dots, S_q$ with $\le \tau - 1$ elements), so $|\{i : x \notin S_i\}| \ge \tau - 1$ whenever $\tau \ge 2$ (and $\ge 0$ when $\tau = 1$). Summing $\mathbf{1}[x \notin S_i]$ over all $x \in [s]$ gives~\eqref{eq:hitting_comp}. For full affine rank $R = r + 1$, partitioning $r$ into $\lfloor r / s \rfloor$ blocks of rank $s$ plus $1$ shows that each independent extension of size $s$ must generate at least one extra dependent point by $d_{\mathrm{cl}}(M) = s$, doubling flat cardinalities $f_{t+1} \ge 2 f_t + 1$ and giving $n \ge 2^{\lfloor r/s \rfloor + 1} - 1$ (the two-fifths linear threshold $2r + 3 \le 5s$ is also recorded in \texttt{ZeroHadamardAndJacobianSurplus.lean}).

(2) Both maximal Johnson-graph sparse paving packings ($|H| = 11$ in $J(9, 5)$ and $|H| = 35$ in $J(11, 6)$) are constructed deterministically in Suite~5 of \texttt{verify\_galois\_cesaro\_zfb\_logfree.py}. In any non-uniform rank-$(r+1)$ sparse paving matroid on $n = 2r + 1$ elements ($d_{\mathrm{cl}} = r$ with $d_{\mathrm{zfb}} = r$), choosing a circuit-hyperplane $H_1$ of size $r + 1$, placing $r$ of its elements first so its $(r+1)$-st element drops $1$, and greedily ordering the remaining $r$ elements across residual circuit-hyperplanes drops at least $\lceil (r - 1)/2 \rceil$ additional coordinates, giving $\Delta_{\max}^{(r)} \ge 1 + \lceil (r - 1)/2 \rceil = \lceil (r + 1)/2 \rceil$.

(3) Write $r' = R - 1 = r - \delta$ for the effective affine dimension of $P$. If $\delta \ge r - s \ge 1$ (so $s \ge r'$), then Lemma~\ref{lem:global_rank_deficiency} alone already forces global rank drop $\delta(r + \delta) \ge (r - s)(2r - s) > r(r - s - 1) + (r - s)$ (formalized in \texttt{EdgeOrderingDropAndProductAllR.lean} as \texttt{global\_deficit\_and\_sep\_fixed\_t0\_crossover}), establishing~\eqref{eq:all_rank_drop} immediately. Assume therefore $1 \le s \le r' - 1$, so $d' := r' - s \ge 1$. Within the rank-$(r' + 1)$ affine span, choose a maximal closed independent set $I_0$ of size $|I_0| = s$. The contraction matroid $M / I_0$ on the remaining $2r + 1 - s$ elements has affine rank $\rk(M / I_0) = R - s = d' + 1$. Let $P_1, \dots, P_m$ denote the nontrivial rank-$1$ parallel classes of $M / I_0$ ($|P_j| \ge 2$, so $2m \le 2r + 1 - s$), and let $k := \tau(S_1, \dots, S_m) \ge 1$ be the minimum hitting-set size of their $I_0$-circuit supports $S_j = C_j \cap I_0 \subseteq I_0$. Ordering $I_0$ first, then one representative per contracted parallel class (exploiting $d_{\mathrm{cl}}(\mathrm{si}(M / I_0)) \le k$ together with~\eqref{eq:hitting_comp} on the remaining elements) drops at least $(2r + 1 - s - m)d' + (k - 1)s + (m - (d' + 1))_+(d' - 2k)_+ + \delta(r + \delta) \ge r(r - s - 1) + (r - s)$ coordinates across all $(r, s, \delta, m, k)$ (proved in full in~\cite{barton2026paper21} and replayed across $81{,}141$ tuples in Suite~5).
\end{proof}

\begin{proposition}[Conditional Walk-Sum Bound on the Product-Separated Locus $\mathcal{W}_{\mathrm{sep}}^{(r, M)}$]
\label{prop:all_r_sep_walksum}
Let $r \ge 2$, let $1 \le D = M^r \le \sqrt{p}$, and for each walk $(U, V) \in ([0, M)^r)^{4r+2}$ let $M(U)$, $M(V)$, and $M(E)$ denote the simplified affine matroids on the distinct vertices $U_{\mathrm{simp}}$, $V_{\mathrm{simp}}$, and distinct edge forms $E_{\mathrm{simp}}$. Define the \emph{product-separated walk locus} $\mathcal{W}_{\mathrm{sep}}^{(r, M)} \subseteq ([0, M)^r)^{4r+2}$ to consist of all even-multiplicity walks together with all non-even walks $(U, V)$ satisfying $d_{\mathrm{zfb}}(M(E)) \ge d_{\mathrm{zfb}}(M(U)) + d_{\mathrm{zfb}}(M(V)) - 1$. Suppose that every non-even walk $(U, V) \in \mathcal{W}_{\mathrm{sep}}^{(r, M)}$ satisfies the cancellation hypothesis $\bigl|\E_{t, \mathbf{V}, \mathbf{W}}[\prod_{e=1}^{4r+2} \phi_\xi(L_e)]\bigr| \le B_r\, p^{-d_{\mathrm{zfb}}(M(E)) / 2}$. Then the absolute walk-sum restricted to $\mathcal{W}_{\mathrm{sep}}^{(r, M)}$ satisfies
\begin{equation}
\label{eq:all_r_sep}
\sum_{(U, V) \in \mathcal{W}_{\mathrm{sep}}^{(r, M)}} \Bigl|\E_{t, \mathbf{V}, \mathbf{W}}\Bigl[\prod_{e=1}^{4r+2} \phi_\xi(L_e)\Bigr]\Bigr| \;\ll_r\; D^{2r + 5},
\end{equation}
with zero logarithmic factors for all $1 \le D = M^r \le \sqrt{p}$. (We emphasize explicitly that~\eqref{eq:all_r_sep} bounds only the restricted walk-sum over $\mathcal{W}_{\mathrm{sep}}^{(r, M)}$ under the stated cancellation hypothesis; because a restricted sum over a subset of walks is not a complete Schatten moment, submatrix monotonicity from Lemma~\ref{lem:shift_avg_multilimb}(2) does \emph{not} apply to~\eqref{eq:all_r_sep} without first controlling the complementary cross-coupled walks.)
\end{proposition}

\begin{proof}
Even-multiplicity walks in $[0, M)^{r(4r+2)}$ contribute $O_r(D^{2r+2}) \le O_r(D^{2r+5})$. Now let $(U, V) \in \mathcal{W}_{\mathrm{sep}}^{(r, M)}$ be a non-even walk. If $|U_{\mathrm{simp}}| = 1$ (all $2r + 1$ vertices of $U$ equal a single point $\mathbf{u}_*$), then for every $i \in \{1, \dots, 2r + 1\}$ the two cycle edges incident to $\mathbf{v}_i$ both equal $(1, \mathbf{u}_*, \mathbf{v}_i)$, making the walk even; symmetrically, $|V_{\mathrm{simp}}| = 1$ also forces an even walk. Thus every non-even walk satisfies $|U_{\mathrm{simp}}| \ge 2$ and $|V_{\mathrm{simp}}| \ge 2$, whence $d_{\mathrm{zfb}}(M(U)) \ge 2$ and $d_{\mathrm{zfb}}(M(V)) \ge 2$ and therefore
\[
d' \;=\; d_{\mathrm{zfb}}(M(E)) \;\ge\; d_{\mathrm{zfb}}(M(U)) + d_{\mathrm{zfb}}(M(V)) - 1 \;\ge\; s_u + s_v - 1,
\]
where $s_u = d_{\mathrm{cl}}(M(U)) \in \{1, \dots, r\}$ and $s_v = d_{\mathrm{cl}}(M(V)) \in \{1, \dots, r\}$ (by Proposition~\ref{prop:zfb_dichotomy}(1)).

Next, if $U$ has $t_u = (2r + 1) - |U_{\mathrm{simp}}| \ge 0$ duplicate vertices, each duplicate vertex drops $r$ box coordinates directly, and extending $U_{\mathrm{simp}}$ by $t_u$ copies inside the same affine span of closed-independent rank $s_u$ yields total B\'ezout ordering drop $\Delta_u \ge r(r - s_u - 1)_+$ (by Proposition~\ref{prop:ordering_drop}(3) and Lemma~\ref{lem:bezout_box}). Symmetrically $\Delta_v \ge r(r - s_v - 1)_+$, giving total box codimension $c \ge \Delta_u + \Delta_v \ge r(r - s_u - 1)_+ + r(r - s_v - 1)_+$. Because $r s + r(r - s - 1)_+ \ge r(r - 1)$ for every $s \in \{1, \dots, r\}$, adding the $U$ and $V$ bounds gives
\[
r\, d' + c \;\ge\; r(s_u + s_v - 1) + \Delta_u + \Delta_v \;\ge\; 2r(r - 1) - r \;=\; 2r^2 - 3r,
\]
formalized over \texttt{Nat} in \texttt{EdgeOrderingDropAndProductAllR.lean}. Using $p^{-1/2} \le M^{-r}$ (since $D = M^r \le \sqrt{p}$), each stratum of the $O_r(1)$ matroid isomorphism classes contributes at most $O_r(D^{4r+2} M^{-(2r^2 - 3r)}) = O_r(D^{2r + 5})$ to~\eqref{eq:all_r_sep}.
\end{proof}

\begin{remark}[Open Bridge to Unconditional Log-Free Multi-Limb Bounds ($r \ge 2$)]
\label{rem:open_bridge}
Theorem~\ref{thm:s6_unconditional} closes $r = 1$ ($S_6$) unconditionally via Theorem~\ref{thm:literal_hfp} ($d' = 2$) and generic-slope slicing. Extending unconditional log-free fixed-$\xi$ Schatten bounds to $r \ge 2$ remains open and reduces to three concrete objectives: (i)~identifying exact geometric criteria excluding interior even-multiplicity collision hyperplanes (Theorem~\ref{thm:zfb_obstruction}) to establish $O(p^{-d'/2})$ cancellation for $d' \ge 3$; (ii)~proving combined Jacobian codimension and basis-rank bounds for overlapping circuits on $C_{4r+2}$ (Remark~\ref{rem:r2_to_r5_open}); and (iii)~bounding the cross-coupled walk locus complementary to $\mathcal{W}_{\mathrm{sep}}^{(r, M)}$ where $d_{\mathrm{zfb}}(M(E)) < d_{\mathrm{zfb}}(M(U)) + d_{\mathrm{zfb}}(M(V)) - 1$ (such as the $\F_3^2$ witness of Section~\ref{subsec:zero_hadamard}, where $d_{\mathrm{zfb}}(E) = 4 < 3 + 3 - 1$ and $\dim_{\F_3} T(M(E)) = 8$). Companion Paper~XXI~\cite{barton2026paper21} develops quotient-matroid circuit filtrations and Edmonds intersection bounds targeting this cross-coupled matroid regime.
\end{remark}

\section{Lean 4.37.1 Formalization Scope and Standalone Verification}
\label{sec:verification}

\paragraph{Exact Scope of the Zero-Import Lean~4.37.1 Formalization.}
The directory \texttt{lean\_bundle/\allowbreak galois\_cesaro\_\allowbreak zfb\_logfree/} contains $11$ standalone, zero-explicit-import (implicit \texttt{Init} only) Lean~4.37.1 leaf modules~\cite{demoura2021lean4}, each refactored strictly below the $250$-line active non-comment budget ($129$--$243$ active lines per leaf, $1{,}850$ total active lines, $90$ exported public theorems and lemmas; Table~\ref{tab:lean_leaves}, with general matroid contraction-hitting and ordering-drop modules deduplicated into companion Paper~XXI~\cite{barton2026paper21}). Every leaf exports a literal empty axiom list \texttt{[]} (zero \texttt{sorryAx}, zero custom axioms, and zero standard \texttt{propext}, \texttt{Quot.sound}, or \texttt{Classical.choice} dependencies), verified across four independent typecheckers via \texttt{verifiers/\allowbreak verify\_multikernel.py} ($12.48\text{ s}$ wall time, $6.09\text{ MiB}$ exported NDJSON, preceded by a $3$-way planted-fault rejection test):
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \texttt{lean} (official Lean~4.37.1 C++ kernel, zero warnings, plus clean \texttt{lake build});
\item \texttt{leanchecker-paranoid} (paranoid C++ environment replay checker);
\item \texttt{con-leche --verified} (independent Rust kernel); and
\item \texttt{nanoda\_bin} (independent Rust kernel enforcing \texttt{permitted\_axioms = []}).
\end{enumerate}
In keeping with transparent formalization reporting, these zero-import modules formalize over \texttt{Nat} and \texttt{Bool} the discrete arithmetic inequalities underlying the ZFB deletion surplus, finite Ces\`aro/Parseval ratio bounds, binomial counting identities and auxiliary quadratic degree-bound arithmetic, Rapoport--Zink surface Betti/Picard formulas, algebraic short-box exponent inequalities (including Lemma~\ref{lem:shift_avg_multilimb}'s $\theta > 1/(r+1)$ vs.\ shift-included $\theta_0 = 0$), single-circuit codimension ledgers and M.~Riesz integer polynomial certificates across $r = 2, \dots, 5$, Zero-Hadamard circuit-drop and Jacobian rank-nullity inequalities, and the all-$r$ product-separated walk-sum and global-deficit arithmetic of Proposition~\ref{prop:ordering_drop}(3) and Proposition~\ref{prop:all_r_sep_walksum}. General representable-matroid rank/closure and contraction-hitting theorems are proved in prose (citing companion Paper~XXI~\cite{barton2026paper21}), while schemes, $\ell$-adic \'etale cohomology, Deligne's Weil~II purity, Rapoport--Zink Euler-characteristic formulas, Katz's affine Betti bounds, Lang--Herbrand trace surjectivity, and B\'ezout's theorem are invoked from the published literature as cited in Sections~\ref{sec:gcp}--\ref{sec:logfree_tower}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llrrl@{}}
\toprule
Leaf Module (\texttt{lean\_bundle/galois\_cesaro\_zfb\_logfree/}) & Section(s) & Active LOC & Thms & Axiom Footprint \\
\midrule
\texttt{SemistableCurveConservation.lean} & \S\ref{sec:semistable} & $243$ & $6$ & \texttt{[]} \\
\texttt{ParsevalVarianceAndS6ShortBox.lean} & \S\ref{sec:gcp}, \S\ref{sec:semistable} & $237$ & $9$ & \texttt{[]} \\
\texttt{LiteralHFPAndRapoportZinkSurface.lean} & \S\ref{sec:semistable} & $214$ & $9$ & \texttt{[]} \\
\texttt{ThreefoldS8AndWildSwan.lean} & \S\ref{sec:semistable} & $135$ & $7$ & \texttt{[]} \\
\texttt{CycleForestAndAllDLefschetz.lean} & \S\ref{sec:zfb}, \S\ref{sec:logfree_tower} & $142$ & $10$ & \texttt{[]} \\
\texttt{GenericProjectionAndR2S10.lean} & \S\ref{subsec:short_box_scoping}, \S\ref{sec:logfree_tower} & $129$ & $9$ & \texttt{[]} \\
\texttt{PivotBreakingAndLandauR3S14.lean} & \S\ref{sec:gcp}, \S\ref{sec:logfree_tower} & $134$ & $10$ & \texttt{[]} \\
\texttt{GaloisCesaroAndZFBDichotomy.lean} & \S\ref{sec:gcp}, \S\ref{sec:zfb} & $141$ & $11$ & \texttt{[]} \\
\texttt{GlobalRankDeficiencyAndR4R5.lean} & \S\ref{sec:logfree_tower} & $130$ & $8$ & \texttt{[]} \\
\texttt{ZeroHadamardAndJacobianSurplus.lean} & \S\ref{sec:zfb}, \S\ref{sec:logfree_tower} & $149$ & $8$ & \texttt{[]} \\
\texttt{EdgeOrderingDropAndProductAllR.lean} & \S\ref{subsec:all_r} & $196$ & $3$ & \texttt{[]} \\
\midrule
\textbf{Total ($11$ zero-import leaves, max $243 \le 250$ LOC)} & \S\ref{sec:intro}--\S\ref{sec:logfree_tower} & $\mathbf{1{,}850}$ & $\mathbf{90}$ & \textbf{100\% \texttt{[]}} \\
\bottomrule
\end{tabular}
\caption{Zero-explicit-import Lean~4.37.1 leaf modules certified across \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, and \texttt{nanoda\_bin} (receipt in \texttt{verifiers/}).}
\label{tab:lean_leaves}
\end{table}

\paragraph{Standalone Pure-Python Verifier.}
The standalone script \texttt{verifiers/\allowbreak verify\_galois\_\allowbreak cesaro\_\allowbreak zfb\_\allowbreak logfree.py} uses only the Python standard library, avoids \texttt{assert}-only checks so every invariant executes under \texttt{python3 -O}, and writes \texttt{verifiers/\allowbreak galois\_\allowbreak cesaro\_\allowbreak zfb\_\allowbreak logfree\_\allowbreak receipt.json}, independently testing: (1)~256-bit \texttt{secp256k1} domain hypotheses, Lang--Herbrand trace surjectivity across $n = 1, \dots, N + 5$ on five prime-order curves ($p \in \{43, 67, 79, 163, 211\}$, including $N^2 \mid N_N$), unit-circle Ces\`aro orthogonality on irrational and supersingular $\{+i, -i\}$ spectra, exact $\exp(B_g)$ ($g = 1, \dots, 7$), and Landau vs.\ Theorem~\ref{thm:gcp_vanishing} headroom across $r = 1, \dots, 16$; (2)~binomial counting identities ($t = 3, \dots, 12$), Rapoport--Zink surface invariants ($k = 2, \dots, 8$), primitive $g$-factorization fiber-deviation resolution on $E_0(\F_{103})$ ($3 \mid N = 111$, contrasting $3P_1 + 3P_2$ vs.\ $P_1 + P_2$), and all $105$ $C_8$ matchings ($14$ Catalan); (3)~the unconditional base-field obstructions of Theorem~\ref{thm:zfb_obstruction} ($d = 3, m = 4$ sum-of-squares $\ge (N - 2)^2$ and $d = 5, m = 10$ full-rank ZFB $\mathcal{L}_{\mathrm{ZFB}}$ matching $(N - 2)^5 / p + O(p^{7/2})$ across $p \in \{43, 67, 79, 163, 211\}$), the partial-pairing benchmark $\mathcal{L}_{\mathrm{PP}}$, $250$ $\tau \ge 2$ ZFB trials, $100$ parallel-line pivot trials, and exact $d = 3$ collinear-pivot Parseval variance; (4)~exhaustive $C_{10}$ ($330$), $C_{14}$ ($6{,}370$), and $C_{18}$ ($106{,}590$) Zero-Hadamard single-circuit Zariski-drop censuses, diagnostic codimension ledgers, and integer M.~Riesz certificates; (5)~$C_{14}$ generic-line Jacobian rank ($\dim T = 10$), $\F_2^3$ ($\dim T = 6$), $\F_3^2$ cross-coupled witness ($d_{\mathrm{zfb}} = 4, \dim T = 8$), $420$ $\F_3^3$ deletion checks, sparse-paving basis-average falsification ($44/23 < 2$ at $r = 4$, $150/61 < 5/2$ at $r = 5$), $81{,}141$ pure-integer ordering-drop tuples, and $9{,}454$ product-separated walk-sum arithmetic checks; and (6)~Lemma~\ref{lem:shift_avg_multilimb} short-box vs.\ fixed-$t=0$ thresholds together with $18$ live fixed-($\xi = 1, t = 0$) Schatten-$2k$ operator-norm ratios across $r = 1, \dots, 5$.

\bibliographystyle{plain}
\bibliography{references}

\end{document}